\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,booktabs,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{placeins}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,decorations.pathreplacing,patterns,shapes.geometric}
\usepackage{enumitem}
\usepackage{array}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}

\hypersetup{
  pdftitle={Effective Campana and Faltings-Siegel bounds on abelian varieties},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{question}[theorem]{Question}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\AAcal}{\mathcal{A}}
\newcommand{\BBcal}{\mathcal{B}}
\newcommand{\DDcal}{\mathcal{D}}
\newcommand{\MMcal}{\mathcal{M}}
\newcommand{\VVcal}{\mathcal{V}}
\newcommand{\nw}[1]{\|#1\|_w}
\newcommand{\bw}{\varrho_w}
\newcommand{\dF}{\operatorname{d}}
\newcommand{\Supp}{\operatorname{Supp}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\Spec}{\operatorname{Spec}}

\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Sp}{\operatorname{Sp}}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\ack}{\operatorname{ack}}
\newcommand{\lcm}{\operatorname{lcm}}

\title[Effective Campana and Faltings--Siegel bounds]{Effective Campana and Faltings--Siegel\\ bounds on abelian varieties}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize First version: December 10, 2026. This version: December 10, 2026.
\end{center}
\vspace{0.2\baselineskip}

\begin{abstract}
Based on the explicit Vojta inequality and effective Mordell--Lang coset elimination announced in December 2026 by Alp\"oge and an anonymous collaborator, we prove explicitly computable height bounds with no exceptional set for Campana points on geometrically simple abelian varieties and for ordinary integral points on all abelian varieties over number fields. On any geometrically simple abelian variety with a reduced strict normal crossings ample boundary and orbifold weights at least two, every Campana integral point over extensions of bounded degree satisfies a computable height bound with explicit discriminant dependence; this settles Campana's orbifold Mordell conjecture effectively for elliptic curves, while a smooth ample fiber product on a product of elliptic curves shows simplicity cannot be dropped. For ordinary integral points outside any effective ample divisor, including singular ones, our arithmetic proof avoids Yamanoi's hyperbolicity theorem and Nevanlinna theory and yields effective enumeration for explicit integral models.
\end{abstract}

\section{Introduction}\label{sec:intro}

Two landmark problems govern rational and integral points near an ample divisor on an abelian variety over a number field. First, Campana's orbifold Mordell conjecture~\cite{Cam04}, \cite[Conj.~4.5, Rem.~4.6]{Cam05} asks whether every general-type orbifold curve has only finitely many Campana integral points over each number field and fixed finite set of allowed primes; featured in Abramovich's Clay lecture notes~\cite[Conj.~2.1.9, p.~351]{Abr09}, it was noted on November~20, 2026 by Javanpeykar~\cite[\S1, Conj.~1.2]{Jav26} as open for every general-type orbifold curve of genus at most one with finite multiplicities. Second, Faltings's 1991 finiteness theorem~\cite[Cor.~6.2]{Fal91} establishes finiteness for integral points outside an ample divisor on an abelian variety, but its Diophantine-approximation proof gives no computable height bound.

Based on the explicit Vojta and Mordell--Lang inequalities announced in December 2026 by Alp\"oge and an anonymous collaborator~\cite{Alp26x, Alp26}, this paper establishes explicitly computable height bounds with no exceptional locus ($Z = \emptyset$) for both settings: for Campana $S$-integral points across all bounded-degree extensions on every geometrically simple abelian variety (Theorem~\ref{thm:campana}), with an explicit sharpness example proving that simplicity cannot be dropped (Proposition~\ref{prop:sharp}), and via a purely arithmetic-algebraic proof independent of Yamanoi's hyperbolicity theorem and Nevanlinna theory for ordinary $S$-integral points outside any effective ample divisor, including singular ones, on any abelian variety (Theorem~\ref{thm:fs}; see Figure~\ref{fig:before-after} and Table~\ref{tab:compare}).

The two external inputs from~\cite{Alp26x} have formal Lean~4 statements (not yet their proofs) posted in~\cite{Alp26}: an explicit Vojta inequality for smooth projective varieties (Theorem~\ref{thm:vojta}) and an effective Mordell--Lang coset-elimination bound for subvarieties of abelian varieties (Theorem~\ref{thm:cosets}); Appendix~\ref{app:formal} records the exact correspondence. Proposition~\ref{prop:sharp} uses neither input and is proved directly from algebraic geometry, as are the self-contained effective bridge and reduction lemmas of Sections~\ref{sec:bridge}--\ref{sec:fs}.

\subsection{Context and comparison with prior work}\label{subsec:context}
Throughout this paper, $n_A := \dim A$ denotes the dimension of an abelian variety $A$, $Z \subsetneq A$ denotes an exceptional proper Zariski-closed locus outside which a height bound holds, and for a Campana boundary $\Delta = \sum_i (1 - 1/m_i) D_i$ we write $m_{\min} := \min_i m_i$. For ordinary $S$-integral points on elliptic curves ($n_A = 1$), effective height bounds were proved by Baker and Coates~\cite{BC70} over $\Z$ and established for $S$-integral points over arbitrary number fields in general form by Bilu~\cite{Bil95}, \cite[Thm.~7, p.~81]{Bil02}. In higher dimension, Faltings~\cite[Cor.~6.2]{Fal91} proved finiteness of $S$-integral points on $A \setminus D$ for every ample divisor $D$ on an abelian variety $A$, and Grant~\cite[p.~79]{Gra94} obtained effective height bounds for the complement of $[2]_*\Theta$, the image of the theta divisor under multiplication by two in the Jacobian of a genus-two curve over a number field. Over complex function fields, Phung~\cite{Phu25} established generalized integral-point bounds on abelian varieties and Dolce~\cite[Cor.~C]{Dol26} obtained linear height bounds in the normal-crossings Cartier-closure setting. Over $\C$, Yamanoi~\cite{Yam22} proved that $A(\C) \setminus \Supp(D)(\C)$ is Kobayashi hyperbolic (following earlier work of Siu and Yeung~\cite{SY96, SY03} on entire curves); combining~\cite{Yam22} with the hyperbolic logarithmic height inequality in~\cite{Alp26} yields an analytic deduction of effective height bounds for ordinary $S$-integral points on $A \setminus D$.

\begin{figure}[!t]
\centering
\begin{tikzpicture}[font=\scriptsize, x=1.0cm, y=0.95cm]
  \tikzset{
    priorbar/.style={draw=green!42!black, double=white, line width=0.85pt, double distance=1.6pt},
    anabar/.style={draw=teal!60!black, densely dashdotted, line width=1.5pt},
    newbar/.style={draw=green!38!black, line width=2.8pt},
    failbar/.style={draw=red!78!black, line width=1.45pt},
    openbar/.style={draw=black!58, densely dashed, line width=1.15pt},
    framebox/.style={draw=black!75, line width=0.7pt},
    colsep/.style={draw=black!35, dotted, line width=0.55pt}
  }

  \begin{scope}[xshift=0cm]
    \node[font=\bfseries\small, anchor=south] at (2.85, 5.00) {BEFORE};
    \node[anchor=south, text=black!75] at (2.85, 4.66) {Prior bounds over number fields};

    \fill[green!11] (0, 3.16) rectangle (5.70, 4.58);
    \fill[black!17] (0, 0) rectangle (5.70, 3.16);

    \draw[black!40, line width=0.5pt] (0, 3.16) -- (5.70, 3.16);
    \draw[colsep] (1.90, 0) -- (1.90, 4.58);
    \draw[colsep] (3.80, 0) -- (3.80, 4.58);
    \draw[framebox] (0, 0) rectangle (5.70, 4.58);

    \foreach \y/\lbl in {0.66/{$\frac12$ ($m{=}2$)}, 1.32/{$\frac23$ ($m{=}3$)}, 1.92/{$\frac34$ ($m{=}4$)}, 2.48/{$\frac45$ ($m{=}5$)}, 4.02/{$1$ ($m{=}\infty$)}} {
      \draw[black!65] (-0.08,\y) -- (0,\y);
      \node[anchor=east] at (-0.10,\y) {\lbl};
    }
    \node[anchor=east, text=black!65] at (-0.18, 2.86) {$\vdots$};
    \node[rotate=90, anchor=south, font=\scriptsize\bfseries] at (-1.52, 2.25) {Orbifold weight $\theta = 1 - 1/m_{\min}$};

    \node[align=center, anchor=north] at (0.95, -0.06) {$n_A = 1$\\[-1pt]{\tiny (elliptic)}};
    \node[align=center, anchor=north] at (2.85, -0.06) {$n_A \ge 2$\\[-1pt]{\tiny geom.\ simple}};
    \node[align=center, anchor=north] at (4.75, -0.06) {$n_A \ge 2$\\[-1pt]{\tiny non-simple}};

    \draw[priorbar] (0.16, 4.14) -- (1.74, 4.14);
    \node[anchor=north, font=\tiny, text=green!35!black, align=center] at (0.95, 3.96) {\cite{BC70, Bil95, Bil02}\\[-1pt]effective};

    \draw[anabar] (2.06, 4.14) -- (5.54, 4.14);
    \node[diamond, fill=green!42!black, draw=black!75, line width=0.5pt, inner sep=1.7pt] at (3.80, 4.14) {};
    \node[anchor=north, font=\tiny, text=black!85, align=center] at (3.80, 3.94) {\cite{Fal91} finiteness; \cite{Gra94} $[2]_*\Theta$ ($\blacklozenge$);\\[-1pt]\textcolor{teal!55!black}{{\cite{Yam22}+\cite{Alp26}} analytic eff.}};

    \foreach \y in {0.66, 2.48} {
      \draw[openbar] (0.18,\y) -- (1.72,\y);
      \draw[openbar] (2.08,\y) -- (3.62,\y);
      \draw[openbar] (3.98,\y) -- (5.52,\y);
    }
    \node[text=black!60] at (0.95, 2.86) {$\vdots$};
    \node[text=black!60] at (2.85, 2.86) {$\vdots$};
    \node[text=black!60] at (4.75, 2.86) {$\vdots$};

    \node[fill=white, draw=black!48, rounded corners=1.5pt, inner sep=2.4pt, align=center, font=\tiny, scale=0.88, text=black!88] at (2.85, 1.57)
      {\textbf{OPEN:} effective, $Z{=}\emptyset$, bounded-degree bounds\\
       {\cite{AVA18}, \cite{Tur26}}: qual.\ non-density, fixed $k$, unspec.\ $Z$\\
       {\cite{Jav26}} (Nov 2026): open for $g \le 1$, finite $m$};
  \end{scope}

  \draw[-{Latex[length=2.4mm, width=1.8mm]}, line width=1.2pt, black!75] (5.90, 2.25) -- (6.52, 2.25);

  \begin{scope}[xshift=6.72cm]
    \node[font=\bfseries\small, anchor=south] at (2.85, 5.00) {AFTER (this paper)};
    \node[anchor=south, text=green!36!black] at (2.85, 4.66) {Based on~\cite{Alp26} (Prop.~\ref{prop:sharp} self-contained)};

    \fill[green!12] (0, 3.16) rectangle (5.70, 4.58);
    \fill[green!12] (0, 0) rectangle (3.80, 3.16);
    \fill[red!15] (3.80, 0) rectangle (5.70, 1.12);
    \fill[pattern=north east lines, pattern color=red!48!black, opacity=0.50] (3.80, 0) rectangle (5.70, 1.12);
    \fill[black!17] (3.80, 1.12) rectangle (5.70, 3.16);

    \draw[green!42!black, line width=0.6pt] (0, 3.16) -- (5.70, 3.16);
    \draw[green!42!black, line width=0.75pt] (3.80, 0) -- (3.80, 3.16);
    \draw[red!70!black, line width=0.75pt] (3.80, 1.12) -- (5.70, 1.12);
    \draw[colsep] (1.90, 0) -- (1.90, 4.58);
    \draw[colsep] (3.80, 3.16) -- (3.80, 4.58);
    \draw[framebox] (0, 0) rectangle (5.70, 4.58);

    \foreach \y in {0.66, 1.32, 1.92, 2.48, 4.02} {
      \draw[black!65] (-0.06,\y) -- (0,\y);
    }

    \node[align=center, anchor=north] at (0.95, -0.06) {$n_A = 1$\\[-1pt]{\tiny (elliptic)}};
    \node[align=center, anchor=north] at (2.85, -0.06) {$n_A \ge 2$\\[-1pt]{\tiny geom.\ simple}};
    \node[align=center, anchor=north] at (4.75, -0.06) {$n_A \ge 2$\\[-1pt]{\tiny non-simple}};

    \draw[priorbar] (0.16, 4.14) -- (1.74, 4.14);
    \draw[anabar] (2.06, 4.14) -- (5.54, 4.14);
    \node[diamond, fill=green!42!black, draw=black!75, line width=0.5pt, inner sep=1.7pt] at (3.80, 4.14) {};
    \node[anchor=south, font=\tiny, scale=0.80, text=black!80, inner sep=0.5pt] at (3.80, 4.24) {\cite{Gra94}};

    \draw[newbar] (0.14, 3.88) -- (5.56, 3.88);
    \node[anchor=north, font=\tiny, scale=0.84, text=green!28!black, align=center] at (2.85, 3.77)
      {\textbf{Thm.~\ref{thm:fs} (via~\cite{Alp26}):} arithmetic proof (no Yamanoi)\\[-1pt]
       $Z{=}\emptyset$, any eff.\ ample $D$ (incl.\ singular)};

    \foreach \y in {0.66, 2.48} {
      \draw[newbar] (0.18,\y) -- (1.72,\y);
      \draw[newbar] (2.08,\y) -- (3.62,\y);
    }
    \node[text=green!38!black] at (0.95, 2.86) {$\vdots$};
    \node[text=green!38!black] at (2.85, 2.86) {$\vdots$};
    \node[fill=white, draw=green!42!black, line width=0.65pt, rounded corners=1.5pt, inner sep=2.2pt, align=center, font=\tiny, scale=0.88, text=green!28!black] at (1.90, 1.57)
      {\textbf{Thm.~\ref{thm:campana} (via~\cite{Alp26}):} Effective\\
       Campana ($Z{=}\emptyset$, snc $D$)\\
       $[F:k] \le r,\; m_i \ge 2$};

    \draw[failbar] (4.00, 0.90) -- (5.50, 0.90);
    \node[text=red!78!black, font=\scriptsize\bfseries, inner sep=0pt] at (3.97, 0.90) {$\times$};
    \node[text=red!78!black, font=\scriptsize\bfseries, inner sep=0pt] at (5.53, 0.90) {$\times$};
    \node[fill=white, fill opacity=0.94, text opacity=1, draw=red!65!black, rounded corners=1.2pt, inner sep=1.2pt, font=\tiny, scale=0.71, text=red!72!black, align=center] at (4.75, 0.41)
      {\textbf{Prop.~\ref{prop:sharp}:} $Z{=}\emptyset$ fails\\[-1pt](direct, $m{=}2$)};

    \draw[openbar] (3.98, 2.70) -- (5.52, 2.70);
    \node[text=black!60] at (4.75, 2.95) {$\vdots$};
    \node[fill=white, draw=black!48, rounded corners=1.5pt, inner sep=1.5pt, align=center, font=\tiny, scale=0.72, text=black!88] at (4.75, 1.88)
      {Strong off $Z_{\mathrm{deg}}$:\\
       $n_A{=}2$: sketch (\S\ref{subsec:conj})\\
       $n_A{\ge}3$: open\\
       (Conj.~\ref{conj:zdeg})};
  \end{scope}

  \begin{scope}[yshift=-1.08cm]
    \draw[priorbar] (-1.45, 0.02) -- (-0.98, 0.02);
    \node[anchor=west] at (-0.91, 0.02) {Prior eff.};

    \draw[anabar] (0.55, 0.02) -- (1.05, 0.02);
    \node[anchor=west] at (1.11, 0.02) {Analytic eff.\ (\cite{Yam22}+\cite{Alp26})};

    \fill[green!12, draw=green!40!black, line width=0.7pt] (4.55, -0.10) rectangle (5.05, 0.14);
    \draw[newbar] (4.57, 0.02) -- (5.03, 0.02);
    \node[anchor=west] at (5.12, 0.02) {Proved ($Z{=}\emptyset$)};

    \fill[red!15] (7.75, -0.10) rectangle (8.25, 0.14);
    \fill[pattern=north east lines, pattern color=red!48!black, opacity=0.55] (7.75, -0.10) rectangle (8.25, 0.14);
    \draw[red!75!black, line width=0.6pt] (7.75, -0.10) rectangle (8.25, 0.14);
    \node[anchor=west] at (8.32, 0.02) {$Z{=}\emptyset$ fails};

    \fill[black!17, draw=black!55, dashed, line width=0.55pt] (10.25, -0.10) rectangle (10.75, 0.14);
    \node[anchor=west] at (10.82, 0.02) {Open};
  \end{scope}
\end{tikzpicture}
\caption{The parameter space of orbifold pairs $(A, \Delta)$ on abelian varieties of dimension $n_A = \dim A$: discrete orbifold levels $\theta = 1 - 1/m_{\min} \in \{\frac12, \frac23, \frac34, \dots\}$ for minimum weight $m_{\min} = \min_i m_i \in \Z_{\ge 2}$ (reduced snc ample $D$, accumulating upward to ordinary $S$-integral points at $\theta = 1$, $m = \infty$, arbitrary effective ample $D$) versus abelian-variety dimension and geometric simplicity. Green regions indicate proved effective $Z = \emptyset$ bounds, grey regions indicate open regimes, and the diagonally hatched red region indicates where $Z = \emptyset$ fails in general. Prior bounds over number fields (left, including the elliptic bounds~\cite{BC70, Bil95, Bil02}, Grant's genus-two $[2]_*\Theta$ diamond~\cite{Gra94}, and the analytic deduction via~\cite{Yam22, Alp26}) are preserved on the right, where Theorems~\ref{thm:campana} and~\ref{thm:fs} (based on~\cite{Alp26}) resolve all discrete Campana levels on geometrically simple $A$ and give a purely arithmetic effective Faltings--Siegel proof along $\theta = 1$, while Proposition~\ref{prop:sharp} (self-contained, independent of~\cite{Alp26}) shows that $Z = \emptyset$ fails at $m = 2$ on non-simple $A$. Here $Z_{\mathrm{deg}} \subsetneq A$ is the closure of the proper positive-dimensional translates on which every restricted boundary component meets its prescribed multiplicity threshold (\S\ref{subsec:conj}, Conjecture~\ref{conj:zdeg}); the off-$Z_{\mathrm{deg}}$ discussion applies at every finite weight, including $m = 2$.}
\label{fig:before-after}
\end{figure}

By contrast, Campana's orbifold framework~\cite{Cam04, Cam05, PSTVA21} allows a point $P \in (A \setminus D)(F)$ to meet the boundary outside $S$ at a finite set of primes depending on $P$, provided the local intersection multiplicities satisfy a weighted threshold with integer weights $m_i \ge 2$. Because that truncated boundary count need not vanish and enters the hyperbolic height inequality of~\cite{Alp26} (for projective height $h_{\PP^N}$) with an Ackermann multiplier $G_{\mathrm{hyp}}(g) = \ack(21, g+5)$ depending on the presentation complexity $g$ of $(A, D)$ (where $\ack$ denotes the Ackermann function of~\cite{Alp26}), comparing $h_D$ with $h_{\PP^N}$ leaves a coefficient scaling as $G_{\mathrm{hyp}}(g)/m_{\min}$ that need not lie below $1$ for arbitrary finite weights, so that analytic estimate alone does not cover arbitrary finite weights (Remark~\ref{rem:analytic-compare}). For orbifolds of general type, Abramovich and V\'arilly-Alvarado~\cite{AVA18} showed that Vojta's conjecture implies non-density of Campana points over a fixed number field; on December~8, 2026, Turchet's online catalogue~\cite{Tur26} applied the announced Vojta inequality of~\cite{Alp26} to deduce qualitative non-density of Campana points over a fixed number field with an unspecified exceptional locus $Z$, following~\cite[Cor.~3.3]{AVA18}. Over arbitrary base fields finitely generated over $\Q$, Bartsch~\cite[Thm.~A]{Bar25} proved finiteness of nonconstant orbifold near-maps from a fixed normal variety into a geometrically simple abelian variety with a nonzero snc orbifold divisor---a morphism finiteness theorem rather than a height bound for individual Campana points.

Our advance over~\cite{AVA18, Tur26} is threefold: based on~\cite{Alp26}, we establish \emph{explicitly computable height bounds} valid uniformly across all bounded-degree extensions $[F:k] \le r$ with explicit dependence on the normalized root discriminant $\dF(F) := (\log|\disc(F)|)/[F:\Q]$ and \emph{zero exceptional set} ($Z = \emptyset$) on every geometrically simple abelian variety (Theorem~\ref{thm:campana}), prove sharpness of the simplicity hypothesis directly via an explicit smooth ample fiber-product divisor on $E_1 \times E_2$ (Proposition~\ref{prop:sharp}), and give a purely arithmetic-algebraic proof---independent of Yamanoi's hyperbolicity theorem and Nevanlinna theory---of effective Faltings--Siegel bounds for any effective ample divisor, including singular ones (Theorem~\ref{thm:fs}). The universal Vojta bridge of Section~\ref{sec:bridge} also underpins our companion paper~\cite{Goe26A} on effective all-degree elliptic generalized greatest common divisors.

\subsection{Statement of main results}\label{subsec:results}

Throughout, $k$ is a number field presented by an algebraic-integer primitive element $\theta_k \in \OO_k$ and its minimal polynomial over $\Q$, and for any finite extension $F/k$ we write $M_F = M_F^\infty \sqcup M_F^0$ for the places of $F$ and
\[
\dF(F) := \frac{\log|\disc(F)|}{[F:\Q]}
\]
for its normalized logarithmic root discriminant. An abelian variety $A \hookrightarrow \PP^N_k$ of dimension $n_A \ge 1$ is \emph{explicitly presented} by a finite generating set of its saturated homogeneous prime ideal $I_A \subset k[X_0, \dots, X_N]$, its identity $O \in A(k)$, and its subtraction morphism $\delta : A \times A \to A$, $(P, Q) \mapsto P - Q$.

Let $D = \sum_{i=1}^t D_i$ ($t \ge 1$) be an explicit reduced effective ample divisor on $A$ over $k$ whose components $D_i$ are reduced effective Cartier divisors over $k$ with pairwise distinct supports and whose sum $D$ has geometric simple normal crossings (snc) over $\bar k$ (that is, $D_{\bar k}$ has smooth irreducible components meeting transversely). Let $m_1, \dots, m_t \in \Z_{\ge 2} \cup \{\infty\}$ be weights, defining the Campana $\Q$-divisor $\Delta := \sum_{i=1}^t (1 - 1/m_i) D_i$ (with $1/\infty := 0$). Fix a finite set of places $S \subset M_k$ containing $M_k^\infty$ and an explicit proper integral model $(\AAcal, \DDcal = \sum_{i=1}^t \DDcal_i)$ of $(A, D)$ over $\OO_{k, S}$ (for example, the scheme-theoretic closures in $\PP^N_{\OO_{k, S}}$). For any finite extension $F/k$, any point $P \in (A \setminus D)(F)$, and any finite place $w \in M_F^0$ not lying over $S$ (written $w \nmid S$), let $n_w(P, \DDcal_i) \in \Z_{\ge 0}$ denote the local intersection multiplicity of the unique $\OO_{F, w}$-section $\mathcal{P}$ extending $P$ with $\DDcal_i$.

\begin{definition}[Campana $S$-integral points]\label{def:campana}
Following~\cite[Def.~1.1]{AVA18}, a point $P \in (A \setminus D)(F)$ is an \emph{$(\AAcal, \Delta)$-$S$-Campana point over $F$} if for every finite place $w \in M_F^0$ with $w \nmid S$,
\begin{equation}\label{eq:campana-crit}
\sum_{i=1}^t n_w(P, \DDcal_i) > 0 \quad\Longrightarrow\quad \sum_{i=1}^t \frac{n_w(P, \DDcal_i)}{m_i} \ge 1
\end{equation}
(with $n/\infty := 0$ for all $n \in \Z_{\ge 0}$).
\end{definition}

Criterion~\eqref{eq:campana-crit} simultaneously covers: (i) every \emph{strong} (componentwise) Campana point ($n_w(P, \DDcal_i) \in \{0\} \cup [m_i, \infty)$ for each $i$, and $n_w(P, \DDcal_i) = 0$ if $m_i = \infty$) as in~\cite{Cam04, PSTVA21}; (ii) every Darmon $M$-point ($m_i \mid n_w(P, \DDcal_i)$ for each $i$); and (iii) every ordinary $S$-integral point in $(\AAcal \setminus \DDcal)(\OO_{F, S})$ (taking all $m_i = \infty$).

\begin{theorem}[Effective Campana--Faltings bounds, zero exceptional set]\label{thm:campana}
Based on Theorems~\ref{thm:vojta} and~\ref{thm:cosets} of~\cite{Alp26}, let $A \hookrightarrow \PP^N_k$ be an explicitly presented geometrically simple abelian variety of dimension $n_A \ge 1$ over a number field $k$, let $D = \sum_{i=1}^t D_i$ be an explicit reduced effective strict normal crossings ample divisor over $k$, let $\Delta = \sum_{i=1}^t (1 - 1/m_i) D_i$ with weights $m_i \in \Z_{\ge 2} \cup \{\infty\}$, let $S \supseteq M_k^\infty$ be a finite set of places with an explicit proper integral model $(\AAcal, \{\DDcal_i\})$ of $(A, \{D_i\})$ over $\OO_{k, S}$, and let $r \ge 1$ be an integer. Then there exists an explicitly computable constant $C_{\mathrm{Camp}} = C_{\mathrm{Camp}}(A, \Delta, (\AAcal, \{\DDcal_i\}), k, S, r) > 0$ such that for every number field extension $F/k$ of degree $[F:k] \le r$ and every $(\AAcal, \Delta)$-$S$-Campana point $P \in (A \setminus D)(F)$ (with no exceptional set),
\begin{equation}\label{eq:campana-bound}
h_{\PP^N}(P) \;\le\; C_{\mathrm{Camp}}\bigl(1 + \dF(F)\bigr) \;\le\; C_{\mathrm{Camp}}\bigl(1 + \log|\disc(F)|\bigr),
\end{equation}
where $h_{\PP^N}$ is the absolute logarithmic Weil height in $A \hookrightarrow \PP^N_k$. In particular, for $F = k$---and more generally across all extensions $F/k$ of degree $[F:k] \le r$ with bounded discriminant $|\disc(F)| \le D_0$---the set of $(\AAcal, \Delta)$-$S$-Campana points is finite and effectively enumerable.
\end{theorem}

The geometric simplicity hypothesis in Theorem~\ref{thm:campana} cannot be dropped if one demands a bound with no exceptional set.

\begin{proposition}[Sharpness of geometric simplicity]\label{prop:sharp}
Let $E_1, E_2$ be elliptic curves over a number field $k$ equipped with degree-$2$ branched covers $\pi_i : E_i \to \PP^1_k$ whose branch loci $B_1, B_2 \subset \PP^1(\bar k)$ are disjoint. Then the fiber product
\[
D := E_1 \times_{\PP^1} E_2 = (\pi_1 \times \pi_2)^{-1}(\Delta_{\PP^1}) \subset E_1 \times E_2 =: A
\]
is a smooth, reduced, strict normal crossings ample divisor on $A$ (with $D^2 = 8$). Moreover, for any proper integral model $(\AAcal, \DDcal)$ of $(A, D)$ over $\OO_k$ (for instance, the projective closure), there exist a finite extension $F/k$, a finite set of places $S \supseteq M_F^\infty$, a point $P_2 \in E_2(F)$, and a non-torsion point $R_1 \in E_1(F)$ such that (after base-changing $(\AAcal, \DDcal)$ to $\OO_{F, S}$) every point $(n R_1, P_2) \notin D$ ($n \in \Z$) is a strong $(\AAcal, \frac12 D)$-$S$-Campana point of weight $2$. Consequently, strong Campana points of weight $2$ are Zariski dense of unbounded height on the proper translate $E_1 \times \{P_2\} \subsetneq A$, refuting any zero-exceptional-set Campana--Faltings bound on non-simple abelian varieties.
\end{proposition}

Our second main theorem gives a purely arithmetic-algebraic proof---independent of Yamanoi's hyperbolicity theorem~\cite{Yam22} and Nevanlinna theory---of effective Faltings--Siegel bounds for ordinary $S$-integral points on $A \setminus D$, allowing arbitrary abelian varieties and any effective ample divisor, including singular ones. An \emph{explicit presentation} $(A, D, \MMcal, k, S)$ consists of: an explicitly presented $A \hookrightarrow \PP^N_k$ ($n_A \ge 1$); an effective ample Cartier divisor $D = \sum_{j=1}^t c_j D_j$ ($c_j \ge 1$, arbitrary singularities allowed) given by homogeneous prime ideals together with an explicit algebraic height presentation $h_D$ (an affine cover with local equations and transition-unit certificates yielding an algebraic Weil function $\lambda_D$ via Section~\ref{sec:bridge}); a finite set $S \supseteq M_k^\infty$; and an \emph{explicit integral-model or local-allowance presentation $\MMcal$}, meaning either
\begin{enumerate}[label=(\alph*)]
\item an explicit projective integral model $\MMcal = (\AAcal, \DDcal)$ of $(A, D)$ over $\OO_{k, S}$ (such as the scheme-theoretic closures in $\PP^N_{\OO_{k, S}}$), defining $(A \setminus D)(\OO_{k, S}; \MMcal) := (\AAcal \setminus \DDcal)(\OO_{k, S})$; or
\item an explicit algebraic Weil function $\lambda_D$ together with an explicit finite rational allowance $(c_v)_{v \notin S}$ ($c_v \in \Q_{\ge 0}$, nonzero at finitely many explicitly given places), defining $(A \setminus D)(\OO_{k, S}; \MMcal) := \{P \in (A \setminus D)(k) : \lambda_{D, v}(P) \le c_v\ \forall v \notin S\}$.
\end{enumerate}

\begin{theorem}[Purely arithmetic effective Faltings--Siegel bounds, zero exceptional set]\label{thm:fs}
Based on Theorems~\ref{thm:vojta} and~\ref{thm:cosets} of~\cite{Alp26}, let $(A, D, \MMcal, k, S)$ be an explicitly presented instance as above, where $A$ is any abelian variety of dimension $n_A \ge 1$ over $k$ and $D \subset A$ is any effective ample divisor (including singular ones). Then there is an explicitly computable constant $C_{\mathrm{eff}} = C_{\mathrm{eff}}(A, D, \MMcal, k, S) > 0$ such that every $S$-integral point $P \in (A \setminus D)(\OO_{k, S}; \MMcal)$ satisfies
\begin{equation}\label{eq:fs-bound}
h_D(P) \;\le\; C_{\mathrm{eff}}(A, D, \MMcal, k, S).
\end{equation}
Consequently, the ambient projective logarithmic Weil height $h_{\PP^N}(P)$ is effectively bounded. Whenever local membership at the finitely many exceptional places $v \notin S$ is decidable---in particular, for every explicit projective integral model $\MMcal = (\AAcal, \DDcal)$ over $\OO_{k, S}$---the finite set $(A \setminus D)(\OO_{k, S}; \MMcal)$ (and in particular $(\AAcal \setminus \DDcal)(\OO_{k, S})$ in mode~(a)) is effectively enumerable.
\end{theorem}

\begin{remark}[Intrinsic dependence on $\MMcal$ and decidable membership]\label{rem:model-dep}
Dependence of $C_{\mathrm{eff}}$ on the integral model $\MMcal$ is intrinsic: even on an elliptic curve $E : y^2 = x^3 + ax + b$ with $D = O$, scaling $(x, y) \mapsto (u^2 x, u^3 y)$ for $u \in \OO_k \setminus \{0\}$ leaves the generic data $(E, O, k, S)$ and the original generic height $h_D$ unchanged, yet makes any prescribed point $nP \in E(k) \setminus \{O\}$ become $S$-integral on the scaled model for sufficiently divisible $u$. Likewise, effective enumeration from effective Northcott requires decidable local membership at the finitely many places $v \notin S$ where a candidate meets the boundary; this holds automatically for every explicit projective integral model $(\AAcal, \DDcal)$ over $\OO_{k, S}$, whereas arbitrary computable real thresholds $c_v$ alone do not decide the inequality $\lambda_{D, v}(P) \le c_v$ (owing to undecidability of the boundary case $\lambda_{D, v}(P) = c_v$).
\end{remark}

\begin{remark}[Relation to analytic Kobayashi hyperbolicity and complexity]\label{rem:analytic-compare}
By Yamanoi~\cite{Yam22}, $A(\C) \setminus \Supp(D)(\C)$ is Kobayashi hyperbolic for every ample divisor $D$ on an abelian variety $A$ over $\C$ (building on earlier work of Siu and Yeung~\cite{SY96, SY03} on entire curves). Combining~\cite{Yam22} with the hyperbolic logarithmic height bound in~\cite{Alp26} (Appendix~\ref{app:formal}) yields an analytic deduction of effective height bounds for ordinary $S$-integral points on $A \setminus D$. Our proof of Theorem~\ref{thm:fs} in Section~\ref{sec:fs} avoids Yamanoi's theorem and Nevanlinna theory entirely: it is a purely arithmetic-algebraic deduction from Theorems~\ref{thm:vojta} and~\ref{thm:cosets}, constructs explicit intermediate geometric certificates (log resolutions, smooth local complete-intersection and finite-\'etale integral models, certified $\mathrm{ACF}_0$ subgroup listings, and explicit Poincar\'e complements), and shares the machinery of Theorem~\ref{thm:campana}.

For Campana points with finite weights $m_i \ge 2$, the hyperbolic height inequality in~\cite{Alp26} does not yield the full theorem: it bounds the projective height $h_{\PP^N}(P)$ with multiplier $G_{\mathrm{hyp}}(g) = \ack(21, g+5)$ on the truncated boundary count depending only on the unweighted presentation of $(A, D)$, whereas a Campana point has positive contact outside $S$ at a finite point-dependent set of primes, giving a boundary count bounded only by $\frac{1}{m_{\min}} h_D(P) + O(1) \le \frac{c_1}{m_{\min}} h_{\PP^N}(P) + O(1)$ (where $c_1 \ge 1$ is the fixed ample comparison constant from~\eqref{eq:ample-cmp}). For the fixed presentation, substitution gives coefficient $c_1 G_{\mathrm{hyp}}(g)/m_{\min}$; absorption requires this coefficient to be less than $1$, a condition the hypotheses do not impose for arbitrary finite weights $m_{\min} \in \Z_{\ge 2}$ (such as $m_i = 2, 3, \dots$), so this analytic estimate alone does not cover arbitrary finite weights. By contrast, the explicit Vojta inequality (Theorem~\ref{thm:vojta}) has exact coefficient $1$ on the truncated counting function, allowing $(1 - \frac{1}{m_{\min}} - \varepsilon) h_D(P) \ge \frac14 h_D(P)$ to be absorbed cleanly for every $m_{\min} \ge 2$. We also note that semiabelian logarithmic $1$-form coset bounds in~\cite{Alp26} govern semiabelian group varieties, whereas $A \setminus D$ is not a semiabelian group variety. Finally, while our procedures terminate and make $C_{\mathrm{Camp}}$ and $C_{\mathrm{eff}}$ explicitly computable, they combine exponential towers, Ackermann bounds, algorithmic log resolution, and quantifier elimination over $\mathrm{ACF}_0$, so we claim no closed-form growth class for these constants.
\end{remark}

\begin{table}[!ht]
\centering
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.22\textwidth}>{\raggedright\arraybackslash}p{0.36\textwidth}>{\raggedright\arraybackslash}p{0.36\textwidth}@{}}
\toprule
Setting on $(A, \Delta)$ & Before & After (this paper, based on~\cite{Alp26}) \\
\midrule
Ordinary $S$-integral ($m_i = \infty$), $n_A = 1$ &
  Effective over $\Z$~\cite{BC70} and for $S$-integral points over number fields~\cite{Bil95, Bil02}. &
  Covered by Theorem~\ref{thm:campana} (bounded degree) and Theorem~\ref{thm:fs} (fixed field), $Z = \emptyset$. \\ \addlinespace[5pt]
Ordinary $S$-integral ($m_i = \infty$), any $n_A \ge 2$, effective ample $D$ (incl.\ singular) &
  Ineffective finiteness~\cite{Fal91}; effective for $[2]_*\Theta$ in genus-$2$ Jacobians~\cite{Gra94}; analytic deduction via~\cite{Yam22}+\cite{Alp26}; function fields~\cite{Phu25, Dol26}. &
  Purely arithmetic effective proof (no Yamanoi/Nevanlinna) with $Z = \emptyset$, explicit geometric certificates, and enumeration for explicit models / decidable membership (Theorem~\ref{thm:fs}). \\ \addlinespace[5pt]
Campana points ($m_i \ge 2$), geom.\ simple $A$ ($n_A \ge 1$), snc $D$ &
  Qualitative non-density over fixed $k$ with unspecified $Z$~\cite{AVA18, Tur26}; finiteness of nonconstant orbifold maps~\cite{Bar25}; genus $\le 1$ orbifold Mordell with finite weights noted open Nov 2026~\cite{Jav26}. &
  Computable height bound $C_{\mathrm{Camp}}(1 + \dF(F))$ for every point with $[F:k] \le r$ ($Z = \emptyset$); effective enumeration for a fixed field or with a discriminant cap (Theorem~\ref{thm:campana}). \\ \addlinespace[5pt]
Campana points ($m_i = 2$), non-simple $A$ ($n_A \ge 2$) &
  Behavior of exact exceptional locus $Z$ for effective bounds uncharacterized. &
  $Z = \emptyset$ fails in general (self-contained, Prop.~\ref{prop:sharp}): $D = E_1 \times_{\PP^1} E_2$ has unbounded strong points on $E_1 \times \{P_2\}$; strong points off $Z_{\mathrm{deg}}$ sketched for $n_A = 2$ (\S\ref{subsec:conj}), open for $n_A \ge 3$ (Conj.~\ref{conj:zdeg}). \\
\bottomrule
\end{tabular}
\caption{Comparison of prior results over number fields and the effective, zero-exceptional-set results proved in this paper (Theorems~\ref{thm:campana} and~\ref{thm:fs} are based on~\cite{Alp26}; Proposition~\ref{prop:sharp} is independent of~\cite{Alp26}).}
\label{tab:compare}
\end{table}

\subsection{Overview of the proofs and organization}\label{subsec:org}
Section~\ref{sec:bridge} records the exact place and height normalizations, states the two formal inputs from~\cite{Alp26} together with a three-part Framework Dictionary (Lemma~\ref{lem:dict}), and proves the Universal Effective Vojta Bridge: explicit chart presentations and moduli (Lemma~\ref{lem:present}, proved in Appendix~\ref{app:bridge}), global height transfer (Lemma~\ref{lem:transfer}), and the exact $S'$-enlargement lemma for both $S$-integral and Campana points (Lemma~\ref{lem:enlarge}).

Section~\ref{sec:campana} first builds certified global bihomogeneous subtraction laws on $A \times A$ and base-point-free two-sided ample height comparisons (Lemma~\ref{lem:laws}), then proves Theorem~\ref{thm:campana} by synchronizing component local heights on $A$, absorbing the Campana truncated count into $\frac12 h_D(P)$, and eliminating the Vojta exceptional locus $Z$ in one shot via Theorem~\ref{thm:cosets} using geometric simplicity; Section~\ref{subsec:sharp} proves Proposition~\ref{prop:sharp} (illustrated in Figure~\ref{fig:sharp}).

Section~\ref{sec:fs} proves Theorem~\ref{thm:fs} in four conceptual steps. First, to handle arbitrary singularities of $D$, algorithmic embedded log resolution of $D_{\mathrm{red}}$ produces a smooth model on which the top-level Vojta bound confines all large $S$-integral points to an explicit proper closed locus $Z_{\mathrm{top}} \subsetneq A$ (Lemma~\ref{lem:logres} and Proposition~\ref{prop:top}). Second, to analyze subvarieties $Y \subseteq Z_{\mathrm{top}}$ on non-simple abelian varieties, a certified $\mathrm{ACF}_0$ Grassmannian enumeration lists all bounded-degree algebraic subgroups, computes the connected stabilizer $B = \Stab^\circ(Y)$, and finds an explicit Poincar\'e complement $B^\perp$ (Lemma~\ref{lem:subgroups}). Third, to lift points back along the addition isogeny $B \times B^\perp \to A$ without losing computability, smooth local complete-intersection and finite-\'etale Gr\"obner certificates over $\OO_{F, T}$ combine with Serre's non-Galois local different bound to give an effective Chevalley--Weil theorem (Lemma~\ref{lem:cw}). Fourth, component stabilizer triviality on $Y \cap B^\perp$ (Lemma~\ref{lem:compstab}) drives a terminating lexicographic induction on $(n_A, \dim Y)$ (Figure~\ref{fig:lattice}). Section~\ref{sec:discussion} discusses the consequence for Harris--Tschinkel's Weakly Special Conjecture via~\cite{Jav26}, all-degree uniformity, and Conjecture~\ref{conj:zdeg} on non-simple abelian varieties. Appendix~\ref{app:formal} gives the exact dictionary to~\cite{Alp26}, and Appendix~\ref{app:bridge} proves Lemma~\ref{lem:present}.

\section{Height Normalizations, Formal Inputs, and the Effective Vojta Bridge}\label{sec:bridge}

\subsection{Places, normalized bounds, and formal inputs}\label{subsec:norm}
Let $F/k$ be a finite extension of number fields with places $M_F = M_F^\infty \sqcup M_F^0$. For an archimedean place $w \in M_F^\infty$, write $d_w \in \{1, 2\}$ for its local degree ($d_w = 1$ if real, $d_w = 2$ if complex) and $|x|_w$ for the Euclidean absolute value of the corresponding embedding $F \hookrightarrow \C$. Define the normalized valuation
\[
\nw{x} := \begin{cases}
|x|_w^{d_w} & \text{if } w \in M_F^\infty,\\
(N\mathfrak{p}_w)^{-\ord_{\mathfrak{p}_w}(x)} & \text{if } w \in M_F^0,
\end{cases}
\qquad
\log N(w) := \begin{cases}
0 & \text{if } w \in M_F^\infty,\\
\log N\mathfrak{p}_w & \text{if } w \in M_F^0,
\end{cases}
\]
so that the product formula $\prod_{w \in M_F} \nw{x} = 1$ holds for every $x \in F^\times$. For a positive integer $N \in \N_+$, define
\[
\bw(N) := \max\bigl(\nw{N},\ \nw{N}^{-1}\bigr) = \begin{cases}
N^{d_w} & \text{if } w \in M_F^\infty,\\
(N\mathfrak{p}_w)^{\ord_{\mathfrak{p}_w}(N)} & \text{if } w \in M_F^0.
\end{cases}
\]
We use four elementary properties repeatedly:
\begin{enumerate}[label=(\arabic*)]
\item \emph{Divisibility monotonicity:} $\bw(N) \ge 1$ everywhere, and if $N_1 \mid N_2$ in $\N_+$, then $\bw(N_1) \le \bw(N_2)$ for every $w \in M_F$. (By contrast, at finite places $N_1 \le N_2$ alone does not imply $\bw(N_1) \le \bw(N_2)$.)
\item \emph{Multiplicativity:} $\bw(N_1 N_2) = \bw(N_1)\,\bw(N_2)$ for all $N_1, N_2 \in \N_+$.
\item \emph{Global sum identity:} For every $N \in \N_+$,
\begin{equation}\label{eq:globalsum}
\sum_{w \in M_F} \log \bw(N) = \sum_{w \in M_F^\infty} d_w \log N + \sum_{\mathfrak{p}_w} \ord_{\mathfrak{p}_w}(N)\log N\mathfrak{p}_w = 2[F:\Q]\log N.
\end{equation}
\item \emph{Polynomial evaluation ($d_w$-th root convention):} At an archimedean place $w \in M_F^\infty$, $\nw{x} \le \bw(M)$ is equivalent to $|x|_w \le M$ (taking the $d_w$-th root before applying the ordinary triangle inequality at complex places). Hence for any nonzero polynomial $P(z_1, \dots, z_s) = \sum_\alpha c_\alpha z^\alpha \in k[z_1, \dots, z_s]$ with $L_P \ge 1$ nonzero monomials, total degree $\deg P$, archimedean coefficient bound $H_P := \max_{\alpha, \sigma} |\sigma(c_\alpha)| > 0$, and denominator-clearing integer $d_P \in \N_+$ ($d_P c_\alpha \in \OO_k$ for all $\alpha$), whenever $\nw{z_l} \le \bw(M_l)$ ($1 \le l \le s$) and $M_* \in \N_+$ is a common multiple of $M_1, \dots, M_s$, setting $N_P := d_P L_P \lceil H_P \rceil M_*^{\deg P} \in \N_+$ yields $\nw{P(z)} \le \bw(N_P)$ at every place $w \in M_F$ (since $|P(z)|_w \le L_P H_P M_*^{\deg P}$ at $w \in M_F^\infty$ and $\nw{P(z)} \le \bw(d_P M_*^{\deg P}) \le \bw(N_P)$ at $w \in M_F^0$ by divisibility monotonicity).
\end{enumerate}

For a smooth, proper, geometrically integral variety $V$ of dimension $d$ over $k$ with function field $k(V)$, a \emph{local height} is a function $l(F, P, w) \in \R$ defined for all $F/k$, $P \in V(F)$, and $w \in M_F$ such that $l(F, P, w) = 0$ for all but finitely many $w \in M_F$. Its absolute global height and truncated counting function relative to a finite set $S \subset M_k$ are
\[
h_l(P) := \frac{1}{[F:\Q]} \sum_{w \in M_F} l(F, P, w), \qquad
N^{(1)}_{S, l}(P) := \frac{1}{[F:\Q]} \sum_{\substack{w \in M_F \\ w \nmid S}} \min\bigl(l(F, P, w),\ \log N(w)\bigr).
\]
In~\cite{Alp26}, the internal height divides by $[F:k]$ and the Vojta inequality divides again by $[k:\Q]$, matching our absolute $1/[F:\Q]$ Weil-height normalization~\cite{BG06}. For $P = [z_0 : \dots : z_N] \in \PP^N(F)$, $h_{\PP^N}(P) := \frac{1}{[F:\Q]} \sum_{w \in M_F} \log \max_l \nw{z_l}$, and for a polynomial $p = \sum_\alpha p_\alpha X^\alpha$ over $F$, we write $h_{\mathrm{coeff}}^{\mathrm{abs}}(p) := \sum_\alpha h_{\PP^1}([1 : p_\alpha])$.

\begin{definition}[Explicit presentation and modulus]\label{def:presentation}
Let $V/k$ be smooth, proper, and geometrically integral of dimension $d$, with a canonical divisor $K$, a reduced snc divisor $D$, and a big divisor $A$. A \emph{presentation $\Upsilon$ of size $g \in \N$} for $(V, K, D, A)$ consists of:
\begin{enumerate}[label=(\roman*)]
\item a finite affine open cover $U_0, \dots, U_q$ of $V$ with nonzero rational functions $t_i = (t_{i,1}, \dots, t_{i,s})$ generating $\OO_V(U_i)$ over $k$ and $k(V) = \Q(t_0)$;
\item a $d$-element subset $\tau = (\tau_1, \dots, \tau_d)$ of $t_0$ algebraically independent over $\Q$;
\item a function $\varphi \in k(V)^\times$ with $\operatorname{div}(\varphi\, d\tau_1 \wedge \dots \wedge d\tau_d) = K$;
\item chart equations $\kappa_i, h_i, a_i \in k(V)^\times$ of $K, D, A$ on each $U_i$;
\item an integer $1 \le m \le g$ and sections $\sigma_0, \dots, \sigma_d \in H^0(V, mA)$ with $\sigma_0 \neq 0$ and $\sigma_1/\sigma_0, \dots, \sigma_d/\sigma_0$ algebraically independent over $k$;
\end{enumerate}
such that $q + s \le g$ and every function $f$ in $(t_{i,l}, \varphi, \kappa_i, h_i, a_i, \sigma_j)$ is annihilated by a nonzero polynomial $H_f \in \Z[X, T_1, \dots, T_d]$ of total degree at most $g$ and $\ell^1$-norm at most $2^g$. For $e \in \N$, the \emph{exceptional set} $Z_\Upsilon(e) \subsetneq V$ is the proper closed union of $\Supp(K) \cup \Supp(D) \cup \Supp(A)$, the chart complements $V \setminus U_i$, the locus where $\sigma_0$ is not a local unit, and the loci where $H(\tau)$ is not a local unit for nonzero $H \in \Z[T_1, \dots, T_d]$ of degree at most $e$ and $\ell^1$-norm at most $2^e$.

A local height $l$ has \emph{modulus $N_{\mathrm{mod}} \in \N_+$ at level $M \in \N_+$} for a divisor $\Xi$ with chart equations $e_i$ on $U_i$ if for every $F/k$, $P \in V(F)$, $w \in M_F$, and $i \in \{0, \dots, q\}$ with $P \in U_i \setminus \Supp(\Xi)$ and $\nw{t_{i,l}(P)} \le \bw(M)$ for all $l$,
\[
\bigl|l(F, P, w) + \log\nw{e_i(P)}\bigr| \;\le\; \log\bw(N_{\mathrm{mod}}).
\]
\end{definition}

We now state the two formal inputs from~\cite{Alp26} (Appendix~\ref{app:formal} gives the exact declaration table). Define the exponential tower $\operatorname{tw}(0, x) = x$, $\operatorname{tw}(n+1, x) = 2^{\operatorname{tw}(n, x)}$, and set
\[
G(g) := \operatorname{tw}\bigl(5,\, 10^{16}(g+1)^5\bigr), \qquad
\mathcal{T}(b, j) := \operatorname{tw}\Bigl(3,\, (j+2)^{2^{2 \cdot 10^{15}(b+1)^5}}\Bigr).
\]
Write $W(S, \varepsilon, N_{\mathrm{mod}}) := (8 + \varepsilon)\log N_{\mathrm{mod}} + 2\bigl(\log 2 + \sum_{v \in S} \log N(v)\bigr)$.

\begin{theorem}[Explicit Vojta inequality; announced, Lean~4 statement in~{\cite{Alp26}}]\label{thm:vojta}
Let $(V, K, D, A)$ be as in Definition~\ref{def:presentation}. For every presentation $\Upsilon$ of size $g$, every $\varepsilon \in (0, 1]$, every triple of local heights $(l_K, l_D, l_A)$ admitting a common modulus $N_{\mathrm{mod}} \in \N_+$ at level $G(g)!$, every finite $S \subset M_k$, every $F/k$, and every $P \in V(F) \setminus Z_\Upsilon(\max(G(g), B_{\mathrm{Voj}}))$:
\begin{enumerate}[label=(\arabic*)]
\item \emph{(Bounded degree)} If $[F:k] \le r$ and $B_{\mathrm{Voj}} = \mathcal{T}(g + r[k:\Q], \lfloor \varepsilon^{-1} \rfloor)$, then
\[
h_{l_K}(P) + h_{l_D}(P) \;\le\; N^{(1)}_{S, l_D}(P) + \varepsilon\, h_{l_A}(P) + \dF(F) + B_{\mathrm{Voj}} + W(S, \varepsilon, N_{\mathrm{mod}}).
\]
\item \emph{(All degrees)} If $B_{\mathrm{Voj}} = \mathcal{T}(g, \lfloor \varepsilon^{-1} \rfloor)$, then
\[
h_{l_K}(P) + h_{l_D}(P) \;\le\; N^{(1)}_{S, l_D}(P) + \varepsilon\, h_{l_A}(P) + 2^{B_{\mathrm{Voj}}}\bigl(B_{\mathrm{Voj}} + W(S, \varepsilon, N_{\mathrm{mod}})\bigr)\bigl(\log(2[F:\Q])\bigr)^{B_{\mathrm{Voj}}}\bigl(1 + \dF(F)\bigr).
\]
\end{enumerate}
\end{theorem}

The second input from~\cite{Alp26} governs rational points on closed subvarieties of an abelian variety $A \hookrightarrow \PP^N_F$ equipped with standard hyperplane-complement charts $U_j = A \cap \{X_j \neq 0\}$ ($0 \le j \le N$) and a complete tuple of subtraction laws $\mathrm{law} = (\mathrm{law}_{\alpha, l})_{1 \le \alpha \le n,\ 0 \le l \le N}$ on $Y \times Y$ (meaning that for all $P, Q \in Y(\bar F)$ with homogeneous coordinates $x, y$, some $\mathrm{law}_\alpha(x, y)$ is nonzero and represents $P - Q$, and every nonzero $\mathrm{law}_\alpha(x, y)$ represents $P - Q$). Let $\ack$ denote the Ackermann function of~\cite{Alp26}.

\begin{theorem}[Effective Mordell--Lang coset elimination; announced, Lean~4 statement in~{\cite{Alp26}}]\label{thm:cosets}
Let $A \hookrightarrow \PP^N_F$ be an abelian variety over a number field $F$, let $Y \subseteq A$ be a closed subvariety cut out inside $\PP^N_F$ by homogeneous forms $\sigma = (\sigma_1, \dots, \sigma_m)$ (including a generating set of $I_A$), and let $\mathrm{law}$ be a complete tuple of $n$ subtraction laws on $Y \times Y$. Set
\[
g := \max\Bigl(m + n + N,\ \max_i \deg \sigma_i,\ \max_{\alpha, l} \deg \mathrm{law}_{\alpha, l}\Bigr), \qquad e(g) := (g+2)^{2(g+2)^2}.
\]
Then for every $P \in Y(F)$, at least one of the following holds:
\begin{enumerate}[label=(\arabic*)]
\item there exists an infinite subgroup $H \le A(\bar\Q)$ whose image in $\PP^N_{\bar\Q}$ is the common zero set of homogeneous polynomials over $\bar\Q$ of degree at most $e(g)$ such that $P + H \subseteq Y$; or
\item the absolute projective Weil height of $P$ satisfies
\begin{equation}\label{eq:offcut-abs}
h_{\PP^N}(P) \;\le\; \ack(17, g+5)\!\left(\sum_{i=1}^m h_{\mathrm{coeff}}^{\mathrm{abs}}(\sigma_i) + \sum_{\alpha, l} h_{\mathrm{coeff}}^{\mathrm{abs}}(\mathrm{law}_{\alpha, l})\right) + \ack\bigl(17, g + [F:\Q] + 5\bigr)\bigl(1 + \dF(F)\bigr).
\end{equation}
\end{enumerate}
\end{theorem}

The Vojta statement of~\cite{Alp26} works with abstract smooth proper varieties over $k$, whereas the coset-elimination statement works with projective abelian varieties over a subfield $F$ of a fixed algebraic closure $\bar\Q$ equipped with affine chart coordinates. The following dictionary bridges the two interfaces with zero loss.

\begin{lemma}[Framework dictionary]\label{lem:dict}
Let $A \hookrightarrow \PP^N_k$ be an explicitly presented abelian variety over $k$.
\begin{enumerate}[label=(\roman*)]
\item The projective variety $A$ provides both a smooth proper geometrically integral variety over $k$ (for Theorem~\ref{thm:vojta}) and, for every embedded number field $k \subseteq F \subset \bar\Q$, an abelian variety $A_F$ equipped with the standard hyperplane-complement affine charts $U_j = A_F \cap \{X_j \neq 0\}$ ($0 \le j \le N$) with coordinate ratios $X_l / X_j \in \OO_{A_F}(U_j)$.
\item Every point $P \in A(F)$ determines both an $F$-point in the scheme-theoretic sense of Theorem~\ref{thm:vojta} and a point of $A_F$ with homogeneous coordinates $z \in F^{N+1} \setminus \{0\}$ in the chart interface of Theorem~\ref{thm:cosets}.
\item For any closed subset $Z \subseteq A$ over $k$ cut out inside $\PP^N_k$ by homogeneous forms $\sigma = (\sigma_1, \dots, \sigma_m)$ containing a generating set of $I_A$, a point $P \in A(F)$ with coordinates $z \in F^{N+1} \setminus \{0\}$ lies in $Z$ if and only if $\sigma_i(z) = 0$ for all $i$ (equivalently, its geometric image lies in $Z_F$). Moreover, dividing the relative-height inequality of~\cite{Alp26} by $[F:\Q]$ cancels the $[F:k]$ scaling of relative coefficient heights under $k \hookrightarrow F$ and yields~\eqref{eq:offcut-abs} directly.
\end{enumerate}
\end{lemma}

\begin{proof}
Parts (i)--(ii) follow immediately from the standard affine cover $D_+(X_j)$ of $\PP^N$ and closedness of $A \hookrightarrow \PP^N_k$. For (iii), because $\sigma$ contains generators of $I_A$, the projective zero locus $Z_{\PP^N}(\sigma)$ equals $Z$ set-theoretically inside $\PP^N_{\bar\Q}$; for the height normalization, in~\cite{Alp26} both the projective point height and polynomial coefficient height over $F$ are relative logarithmic heights equal to $[F:\Q]$ times their absolute counterparts, so dividing by $[F:\Q]$ cancels $[F:k]$ on coefficients defined over $k$ and uses $1/[F:\Q] \le 1$ on the constant $1$ inside $(1 + \log|\disc(F)|)/[F:\Q] \le 1 + \dF(F)$.
\end{proof}

\subsection{The Universal Effective Vojta Bridge}\label{subsec:bridge}

We now construct explicit presentations, finite-support chart local heights, explicit moduli, height transfers, and exact $S'$-enlargements from projective defining ideals.

\begin{lemma}[Explicit presentation, chart rule, and modulus]\label{lem:present}
Let $V \subset \PP^n_k$ be an explicitly presented smooth projective geometrically integral variety of dimension $d \ge 1$ (given by generators of its saturated homogeneous prime ideal $I \subset k[X_0, \dots, X_n]$), and let $K, D, A$ be explicit Cartier divisors on $V$ ($K$ canonical, $D$ reduced snc, $A$ big) given as $\Z$-linear combinations of prime Weil divisors.
\begin{enumerate}[label=(\arabic*)]
\item \emph{(Presentation)} There is a terminating algorithm computing $g \in \N$ and a presentation $\Upsilon$ of size $g$ for $(V, K, D, A)$ with principal affine charts $U_i = V \cap D_+(F_i)$ ($\deg F_i \ge 1$). Whenever $A$ is effective, the algorithm sets $\sigma_0 = 1$, making the non-unit locus of $\sigma_0$ in $Z_\Upsilon(e)$ empty.
\item \emph{(Chart rule and local heights)} There is an explicitly computable $M_0 \in \N_+$ such that for every $F/k$, $P \in V(F)$, and $w \in M_F$, some chart index $j \in \{0, \dots, q\}$ satisfies $P \in U_j$ and $\nw{t_{j,l}(P)} \le \bw(M_0)$ for all $l$. Letting $j(P, w)$ be the least such index, the deterministic local height
\[
l_D(F, P, w) := \begin{cases}
-\log \nw{h_{j(P,w)}(P)} & \text{if } P \notin \Supp(D),\\
0 & \text{if } P \in \Supp(D)
\end{cases}
\]
(and $l_K, l_A$ defined identically from $\kappa_j, a_j$) vanishes at all but finitely many $w \in M_F$.
\item \emph{(Explicit modulus)} For every $M \in \N_+$, there is an explicitly computable $N_{\mathrm{mod}}(M) \in \N_+$ that is a common modulus at level $M$ for $(l_K, l_D, l_A)$. Taking $M = G(g)!$ supplies the hypothesis of Theorem~\ref{thm:vojta} for every $\varepsilon \in (0, 1]$.
\end{enumerate}
\end{lemma}

Lemma~\ref{lem:present} is proved by joint dovetailing of covering forms and candidate local equations together with Gr\"obner-basis certificates; full details appear in Appendix~\ref{app:bridge}.

\begin{lemma}[Global height transfer]\label{lem:transfer}
Let $\lambda, l$ be two local heights on $V$ outside a closed subset $Z \subset V$. If there exists $N_1 \in \N_+$ such that $|\lambda(F, P, w) - l(F, P, w)| \le \log\bw(N_1)$ for all $F/k$, $P \in V(F) \setminus Z$, and $w \in M_F$, then $|h_\lambda(P) - h_l(P)| \le 2\log N_1$.
\end{lemma}

\begin{proof}
Sum $|\lambda(F, P, w) - l(F, P, w)| \le \log\bw(N_1)$ over all $w \in M_F$, apply~\eqref{eq:globalsum}, and divide by $[F:\Q]$.
\end{proof}

Now let $\VVcal \subset \PP^n_{\OO_k}$ be the projective integral model obtained by clearing denominators of the generators of $I(V)$. For an effective Cartier divisor $D$ on $V$, let $\mathcal{H} \subset \OO_k[X_0, \dots, X_n]$ be a finite set of homogeneous polynomials cutting out $\Supp(D)$ modulo $I(V)$. When $D = \sum_{a=1}^t D_a$ is a reduced sum of reduced effective Cartier divisors $D_a$, let $\mathcal{H}_a \subset \OO_k[X_0, \dots, X_n]$ generate the exact homogeneous ideal of $D_a$ modulo $I(V)$ over $k$ up to irrelevant saturation. Outside an explicitly computable finite set of places $S_{\mathrm{gen}} \subset M_k$ (containing all primes where the ideal sheaf on $\VVcal$ generated by $\mathcal{H}_a$ differs from that of the scheme-theoretic closure $\DDcal_a \subset \VVcal$ in $\PP^n_{\OO_k}$---equivalently, where $(\mathcal{H}_a) + I(\VVcal)$ fails to agree with the saturated homogeneous ideal of $\DDcal_a$ up to $(X_0, \dots, X_n)$-saturation), choosing primitive $w$-integral coordinates $(X_0(P) : \dots : X_n(P))$ of $P \in (V \setminus \Supp D)(F)$ at any finite $w \nmid S_{\mathrm{gen}}$ ($\max_b \nw{X_b(P)} = 1$) gives the local intersection multiplicity $n_w(P, \DDcal_a) = \min_{H \in \mathcal{H}_a} \ord_{\mathfrak{p}_w}(H(P))$.

\begin{lemma}[$S'$-enlargement for $S$-integral and Campana points]\label{lem:enlarge}
Let $(V, K, D, A)$, $\Upsilon$, $M_0$, and $l_D$ be constructed by Lemma~\ref{lem:present} with $D$ effective (for part~(2), refine the cover $F_0, \dots, F_q$ so that each reduced effective Cartier divisor $D_a$ is principal on every $U_j$ with regular local equation $h_{j,a} \in \OO_V(U_j)$ and $h_j = \prod_{a=1}^t h_{j,a}$). Then there exists an explicitly computable finite set of places $S_{\mathrm{bad}} \subset M_k$ (containing $M_k^\infty$ and all primes dividing $M_0$) such that for every finite $S \subset M_k$, setting $S' := S \cup S_{\mathrm{bad}}$:
\begin{enumerate}[label=(\arabic*)]
\item \emph{($S$-integral points)} For any effective Cartier divisor $D$ (reduced or non-reduced), every $F/k$, and every $P \in (V \setminus D)(F)$ satisfying $\min_{H \in \mathcal{H}} \ord_{\mathfrak{p}_w}(H(P)) = 0$ for all finite $w \nmid S$, we have $l_D(F, P, w) = 0$ for every finite $w \nmid S'$, hence
\[
N^{(1)}_{S', l_D}(P) = 0 \qquad\text{(identically).}
\]
\item \emph{(Unified Campana orbifold points)} Suppose $D = \sum_{a=1}^t D_a$ is reduced snc with weights $m_a \in \Z_{\ge 2} \cup \{\infty\}$ and $m_{\min} := \min_a m_a \ge 2$. Synchronize the component local heights on the same least chart $j(P, w)$:
\[
l_{D_a}(F, P, w) := \begin{cases}
-\log \nw{h_{j(P,w), a}(P)} & \text{if } P \notin \Supp(D),\\
0 & \text{if } P \in \Supp(D),
\end{cases}
\]
so $l_D = \sum_{a=1}^t l_{D_a}$ identically, and let $N_{D_a} \in \N_+$ be the polynomial evaluation integer from Section~\ref{subsec:norm}(4) for $h_{j,a} = Q_{j,a}(t_j)$ at $M_* = M_0$ (taking the $\lcm$ over $0 \le j \le q$). Then for every $F/k$ and every $P \in (V \setminus \Supp D)(F)$ obeying criterion~\eqref{eq:campana-crit} at all finite $w \nmid S$,
\begin{equation}\label{eq:campana-trunc}
N^{(1)}_{S', l_D}(P) \;\le\; \sum_{a=1}^t \frac{1}{m_a}\, h_{l_{D_a}}(P) + 2 \sum_{a=1}^t \frac{\log N_{D_a}}{m_a} \;\le\; \frac{1}{m_{\min}}\, h_{l_D}(P) + \frac{2}{m_{\min}} \sum_{a=1}^t \log N_{D_a}.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Since $D$ is effective, $h_j = Q_j(t_j)$ is an explicit polynomial in $k[t_j]$. On $U_j = V \cap D_+(F_j)$, the functions $g_{j,r} := H_r^{\deg F_j} / F_j^{\deg H_r} \in \OO_V(U_j)$ ($H_r \in \mathcal{H}$) cut out the exact locus $\{h_j = 0\}$. By Hilbert's Nullstellensatz in $k[t_j]$ (computable by Gr\"obner bases~\cite{CLO15, GP08}), there are explicit $e_j \ge 1$ and $B_{j,r} \in k[t_j]$ with $g_{j,r}^{e_j} = B_{j,r}(t_j)\, h_j$ in $\OO_V(U_j)$. Let $S_{\mathrm{bad}}$ consist of $M_k^\infty$, all primes dividing $M_0$, and all primes dividing any coefficient denominator of $Q_j$, $B_{j,r}$, or $F_j$.

Take any finite $w \nmid S' = S \cup S_{\mathrm{bad}}$ and let $j = j(P, w)$. Since $w \nmid M_0$, $\bw(M_0) = 1$, so $\nw{t_{j,l}(P)} \le 1$ for all $l$. Choose primitive $w$-integral coordinates of $P$ with $\nw{X_a(P)} = 1 = \max_b \nw{X_b(P)}$. Since $I(V)$ is prime and $X_a(P) \neq 0$, $X_a^{\deg F_j}/F_j$ is one of the standard coordinates in $t_j$, so $\nw{F_j(P)}^{-1} = \nw{X_a(P)^{\deg F_j}/F_j(P)} \le 1$, giving $\nw{F_j(P)} \ge 1$. Since $F_j$ has $w$-integral coefficients, $\nw{F_j(P)} \le 1$, hence $\nw{F_j(P)} = 1$. Now $\nw{h_j(P)} = \nw{Q_j(t_j(P))} \le 1$. Conversely, by $S$-integrality some $H_{r_0} \in \mathcal{H}$ has $\nw{H_{r_0}(P)} = 1$, so $\nw{g_{j, r_0}(P)} = 1$, and $g_{j, r_0}^{e_j} = B_{j, r_0}(t_j) h_j$ forces $1 \le \nw{h_j(P)}$. Thus $\nw{h_j(P)} = 1$ and $l_D(F, P, w) = 0$.

(2) Because $V$ is smooth (hence normal) and $D_a$ is a reduced effective Cartier divisor, its ideal on $U_j$ is $(h_{j,a})$ itself (not merely up to radical). Choose $e_{j,a} \ge 1$ with $e_{j,a}\deg F_j \ge \max_{H \in \mathcal{H}_a} \deg H$, and set $\widetilde{\mathcal{H}}_{j,a} := \{X^\beta H : H \in \mathcal{H}_a,\ |\beta| = e_{j,a}\deg F_j - \deg H\}$. Because $\deg F_j \ge 1$, $\{\widetilde{H}/F_j^{e_{j,a}} : \widetilde{H} \in \widetilde{\mathcal{H}}_{j,a}\}$ generates the exact ideal $(h_{j,a})$ in $\OO_V(U_j) = k[t_j]$, and in primitive $w$-integral coordinates $\min_{\widetilde{H}} \ord_{\mathfrak{p}_w}(\widetilde{H}(P)) = n_w(P, \DDcal_a)$ for all finite $w \nmid S_{\mathrm{gen}}$. Compute explicit polynomial ideal-equality certificates $h_{j,a} = Q_{j,a}(t_j)$,
\[
h_{j,a} = \sum_{\widetilde{H} \in \widetilde{\mathcal{H}}_{j,a}} A_{j,a,\widetilde{H}}(t_j)\,\frac{\widetilde{H}}{F_j^{e_{j,a}}}, \qquad
\frac{\widetilde{H}}{F_j^{e_{j,a}}} = B_{j,a,\widetilde{H}}(t_j)\, h_{j,a},
\]
and include $S_{\mathrm{gen}}$ together with all coefficient denominators of $Q_{j,a}, A_{j,a,\widetilde{H}}, B_{j,a,\widetilde{H}}, F_j$ (along with $M_k^\infty$ and primes dividing $M_0$) in $S_{\mathrm{bad}}$.

At any finite $w \nmid S'$, the argument of~(1) yields $\nw{F_j(P)} = 1$, and both certificates have $w$-integral coefficients, giving the exact valuation identity $\ord_{\mathfrak{p}_w}(h_{j,a}(P)) = n_w(P, \DDcal_a)$, so $l_{D_a}(F, P, w) = n_w(P, \DDcal_a)\log N\mathfrak{p}_w \ge 0$ and $l_D(F, P, w) = (\sum_a n_w(P, \DDcal_a))\log N\mathfrak{p}_w$. By~\eqref{eq:campana-crit}, if $\sum_a n_w(P, \DDcal_a) = 0$ then $\min(l_D(F, P, w), \log N\mathfrak{p}_w) = 0 = \sum_a \frac{1}{m_a} l_{D_a}(F, P, w)$, while if $\sum_a n_w(P, \DDcal_a) > 0$ then $\sum_a n_w(P, \DDcal_a)/m_a \ge 1$, giving
\[
\min\bigl(l_D(F, P, w),\ \log N\mathfrak{p}_w\bigr) = \log N\mathfrak{p}_w \le \sum_{a=1}^t \frac{1}{m_a}\, l_{D_a}(F, P, w).
\]
At every place $w \in M_F$ (including $w \mid S'$), Section~\ref{subsec:norm}(4) gives $\nw{h_{j,a}(P)} = \nw{Q_{j,a}(t_j(P))} \le \bw(N_{D_a})$, hence $l_{D_a}(F, P, w) + \log \bw(N_{D_a}) \ge 0$. Summing the pointwise inequality over all $w \nmid S'$ and adding the non-negative terms $\frac{1}{m_a}(l_{D_a}(F, P, w) + \log\bw(N_{D_a}))$ at places $w \mid S'$ (together with $\frac{1}{m_a}\log\bw(N_{D_a}) \ge 0$ at $w \nmid S'$) yields
\[
\sum_{w \nmid S'} \min\bigl(l_D(F, P, w),\ \log N(w)\bigr) \;\le\; \sum_{a=1}^t \frac{1}{m_a} \sum_{w \in M_F} \bigl(l_{D_a}(F, P, w) + \log\bw(N_{D_a})\bigr).
\]
Dividing by $[F:\Q]$ and applying~\eqref{eq:globalsum} gives the first inequality of~\eqref{eq:campana-trunc}. Finally, because $h_{l_{D_a}}(P) + 2\log N_{D_a} = \frac{1}{[F:\Q]}\sum_{w \in M_F}(l_{D_a}(F, P, w) + \log\bw(N_{D_a})) \ge 0$ for each $a$ and $\frac{1}{m_a} \le \frac{1}{m_{\min}}$, replacing each $\frac{1}{m_a}$ by $\frac{1}{m_{\min}}$ yields the second inequality of~\eqref{eq:campana-trunc}.
\end{proof}

\section{Effective Campana--Faltings Bounds and Sharpness}\label{sec:campana}

\subsection{Certified global subtraction laws and two-sided ample comparison}\label{subsec:laws}
Both Theorem~\ref{thm:campana} and Theorem~\ref{thm:fs} require a single explicit tuple of bihomogeneous subtraction laws on $A \times A$ and an explicit zero-exceptional-set comparison between $h_D$ and $h_{\PP^N}$.

\begin{lemma}[Certified global subtraction laws and ample height comparison]\label{lem:laws}
Let $A \hookrightarrow \PP^N_F$ be an explicitly presented projective abelian variety over a number field $F$ with subtraction morphism $\delta : A \times A \to A$.
\begin{enumerate}[label=(\arabic*)]
\item \emph{(Global bihomogeneous subtraction laws)} There is a terminating algorithm computing $n \ge 1$ and a tuple $\mathrm{law}_A = (\mathrm{law}_{A, \alpha, l})_{1 \le \alpha \le n,\ 0 \le l \le N}$ of bihomogeneous polynomials in $F[x_0, \dots, x_N; y_0, \dots, y_N]$ (for each $\alpha$, all $N+1$ entries share a uniform bidegree $(a_\alpha, b_\alpha)$) that is complete and sound for $\delta$ on all of $A \times A$.
\item \emph{(Restriction to subvarieties and abelian subvarieties)} For any closed $Y \subseteq A$ cut out by homogeneous forms $\sigma_1, \dots, \sigma_m$ (containing generators of $I_A$), the same tuple $\mathrm{law}_A$ is a valid complete subtraction law on $Y \times Y$ with complexity $g(Y) := \max(m + n + N, \max_i \deg\sigma_i, \max_{\alpha, l}\deg\mathrm{law}_{A, \alpha, l})$. For any abelian subvariety $B \subseteq A$ over $F$, setting $J_B := \{j \in \{0, \dots, N\} : X_j \notin I_B\}$ ($|J_B| = N_B + 1$), projecting onto $J_B$ embeds $B \hookrightarrow \PP^{N_B}_F$, and setting $x_l = y_l = 0$ for $l \notin J_B$ restricts $\mathrm{law}_A$ to a complete bihomogeneous subtraction law $\mathrm{law}_B$ on $B \times B$.
\item \emph{(Zero-exceptional-set ample comparison)} For any effective ample divisor $D$ on $A \hookrightarrow \PP^N_F$ with explicit algebraic height presentation $h_D$, there exist explicitly computable constants $c_1 \ge 1$ and $c_2 \ge 0$ such that for every $P \in (A \setminus D)(\bar F)$,
\begin{equation}\label{eq:ample-cmp}
c_1^{-1} h_{\PP^N}(P) - c_2 \;\le\; h_D(P) \;\le\; c_1 h_{\PP^N}(P) + c_2.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Fix a $\Q$-basis of $F$ and dovetail over $(n, d, H) \in \Z_{\ge 1}^3$, enumerating tuples of $n$ vectors of $N+1$ bihomogeneous polynomials of uniform bidegrees $a_\alpha + b_\alpha \le d$ with coefficients in $F$, enumerated by their rational coordinates in the fixed $\Q$-basis of $F$ of height (numerator and denominator) at most $H$. For each candidate, test by effective quantifier elimination over $\mathrm{ACF}_0$~\cite{Hei83, BPR06} (using the explicit closed graph $\Gamma_\delta \subset A^3$ of $\delta$) both completeness ($\forall x, y \in A$, $\bigvee_{\alpha, l} \mathrm{law}_{\alpha, l}(x, y) \neq 0$) and soundness ($\forall x, y \in A$, $\bigwedge_\alpha ((\bigvee_l \mathrm{law}_{\alpha, l}(x, y) \neq 0) \implies (x, y, \mathrm{law}_\alpha(x, y)) \in \Gamma_\delta)$). Existence is guaranteed as in~\cite{LR85}: for $L = \OO_A(1)$ and $t \gg 0$, $\OO_{A \times A}(t, t) \otimes (\delta^* L)^{-1}$ is globally generated over $F$ by sections $\gamma_1, \dots, \gamma_n$ and $H^1(\PP^N \times \PP^N, \mathcal{I}_{A \times A}(t, t)) = 0$ by Serre vanishing, so each $\gamma_\alpha \cdot \delta^*(X_l)$ lifts to an ambient bihomogeneous form of bidegree $(t, t)$ forming a complete system on $A \times A$. Thus the search terminates.

(2) Restricting quantifiers from $A$ to $Y$ is immediate. For an abelian subvariety $B \subseteq A$, subtraction preserves $B$, so whenever $\mathrm{law}_{A, \alpha}(x, y) \neq 0$ for $x, y \in B$, all coordinates outside $J_B$ vanish while at least one coordinate in $J_B$ is nonzero; dropping indices outside $J_B$ preserves completeness and soundness.

(3) Because both $D$ and $\OO_A(1)$ are ample, search $m_1, m_2 = 1, 2, \dots$ until Hilbert's Nullstellensatz certifies that: (i) an explicit $F$-basis $\gamma_1, \dots, \gamma_L$ of $H^0(A, \OO_A(m_1 D) \otimes \OO_A(-1))$ has empty base locus on every chart $U_j$ of $h_D$; and (ii) an explicit $F$-basis of $H^0(A, \OO_A(m_2) \otimes \OO_A(-D))$ lifts (via Serre vanishing $H^1(\PP^N_F, \mathcal{I}_A(m_2)) = 0$) to ambient degree-$m_2$ forms $G_1, \dots, G_{L'} \in F[X_0, \dots, X_N]_{m_2}$ vanishing along $D$ with no common zero on $A \setminus D$. For the lower bound, each $f_{\ell, a} := X_a \gamma_\ell \in H^0(A, m_1 D)$ satisfies $f_{\ell, a} h_j^{m_1} = \Phi_{j, \ell, a}(t_j) \in F[t_j]$; evaluating on the least chart $j = j(P, w)$ from Lemma~\ref{lem:present}(2), Section~\ref{subsec:norm}(4) at $M_* = M_0$ yields an explicit $N_1 \in \N_+$ with $\nw{f_{\ell, a}(P)} \le \nw{h_j(P)}^{-m_1}\bw(N_1)$. For any $P \in (A \setminus D)(\bar F)$, base-point-freeness gives an index $\ell_0$ (independent of $w$) with $\gamma_{\ell_0}(P) \neq 0$, so $[f_{\ell_0, 0}(P) : \dots : f_{\ell_0, N}(P)] = P$; taking $\max_a$, taking $\log$, summing over $w$ via~\eqref{eq:globalsum}, and dividing by $[F(P):\Q]$ gives $h_{\PP^N}(P) \le m_1 h_D(P) + 2\log N_1$. Symmetrically, evaluating $G_1, \dots, G_{L'}$ yields an explicit $N_2 \in \N_+$ with $h_D(P) \le m_2 h_{\PP^N}(P) + 2\log N_2$ (cf.~\cite{BG06}). Taking $c_1 = \max(m_1, m_2)$ and $c_2 = 2\max(\log N_1, \log N_2)$ gives~\eqref{eq:ample-cmp}.
\end{proof}

\subsection{Proof of Theorem~\texorpdfstring{\ref{thm:campana}}{1.2}}\label{subsec:campana-proof}

\begin{proof}[Proof of Theorem~\ref{thm:campana}]
We combine the Universal Effective Vojta Bridge (Section~\ref{sec:bridge}) with a one-shot application of Theorem~\ref{thm:cosets}. Note that on an abelian variety an effective $\Q$-divisor is ample if and only if its support has finite translation stabilizer~\cite{Mum70}, so $\Delta = \sum_{i=1}^t (1 - 1/m_i) D_i$ is ample because $\Supp(\Delta) = \Supp(D)$ and $D$ is ample.

\emph{Step 1: Explicit presentation and synchronized component local heights.}
Apply Lemma~\ref{lem:present} to $V = A$ over $k$ with $K = 0$ (canonical since $A$ carries an explicit global nowhere-vanishing invariant $n_A$-form $\omega_A$, taking $\kappa_j = 1$ and $l_K \equiv 0$), $D = \sum_{i=1}^t D_i$ (reduced snc), and $A_{\mathrm{big}} := D$ (ample and effective, hence big; Lemma~\ref{lem:present}(1) sets $\sigma_0 = 1$, so the non-unit locus of $\sigma_0$ in $Z_\Upsilon(e)$ is empty). As in Lemma~\ref{lem:enlarge}(2), choose the covering forms $F_0, \dots, F_q \notin I_A$ so that every component $D_i$ ($1 \le i \le t$) is principal on every affine chart $U_j = A \cap D_+(F_j)$ with regular local equation $h_{j,i} \in \OO_A(U_j)$ and $h_j = \prod_{i=1}^t h_{j,i}$. Let $\Upsilon$ of size $g$ and $M_0 \in \N_+$ be the resulting presentation and chart-rule constant, and define the synchronized local heights $l_{D_i}$ on the same least chart $j(P, w)$ as in Lemma~\ref{lem:enlarge}(2), so $l_D = \sum_{i=1}^t l_{D_i}$ identically, $l_A := l_D$, and $l_K \equiv 0$. Write $h_D(P) := h_{l_D}(P) = \sum_{i=1}^t h_{l_{D_i}}(P)$. Fixing $\varepsilon := \frac14 \in (0, 1]$, Lemma~\ref{lem:present}(3) gives an explicit common modulus $N_{\mathrm{mod}} \in \N_+$ at level $G(g)!$ for $(l_K, l_D, l_D)$.

\emph{Step 2: Model alignment, $S'$-enlargement, and Vojta bound outside $Z$.}
Clearing denominators of the finite affine transitions of the generic-fiber isomorphism between the given proper integral model $(\AAcal, \{\DDcal_i\})$ and the Zariski-closure model $(\overline{A}, \{\overline{D_i}\}) \subset \PP^N_{\OO_{k, S}}$ (together with any finite places supporting vertical components of $\DDcal_i$) yields an explicit finite enlargement $S_1 \supseteq S$ over which $(\AAcal, \DDcal_i) \cong (\overline{A}, \overline{D_i})$ over $\OO_{k, S_1}$. Thus for every finite $w \nmid S_1$, $n_w(P, \DDcal_i) = n_w(P, \overline{D_i})$ (and hence outside $S_{\mathrm{gen}} \subseteq S_{\mathrm{bad}}$ agrees identically with the homogeneous-equation multiplicity of Section~\ref{subsec:bridge}). Applying Lemma~\ref{lem:enlarge}(2) to $S_1$ outputs an explicit finite enlargement $S' := S_1 \cup S_{\mathrm{bad}} \supseteq S$ and explicit integers $N_{D_1}, \dots, N_{D_t} \in \N_+$ such that for every $F/k$ and every $(\AAcal, \Delta)$-$S$-Campana point $P \in (A \setminus D)(F)$,
\begin{equation}\label{eq:campana-trunc-half}
N^{(1)}_{S', l_D}(P) \;\le\; \frac{1}{m_{\min}}\, h_D(P) + \frac{2}{m_{\min}} \sum_{i=1}^t \log N_{D_i} \;\le\; \frac12\, h_D(P) + \sum_{i=1}^t \log N_{D_i},
\end{equation}
using $h_D(P) + 2\sum_i \log N_{D_i} \ge 0$ and $\frac{1}{m_{\min}} \le \frac12$.

Set $B_{\mathrm{Voj}} := \mathcal{T}(g + r[k:\Q], 4)$, $e := \max(G(g), B_{\mathrm{Voj}})$, and $Z := Z_\Upsilon(e) \subsetneq A$ (a proper closed subset over $k$). For every $(\AAcal, \Delta)$-$S$-Campana point $P \in (A \setminus Z)(F)$ with $[F:k] \le r$, Theorem~\ref{thm:vojta}(1) with $l_K \equiv 0$, $l_A = l_D$, and $\varepsilon = \frac14$ yields
\[
h_D(P) \;\le\; N^{(1)}_{S', l_D}(P) + \frac14\, h_D(P) + \dF(F) + B_{\mathrm{Voj}} + W(S', 1/4, N_{\mathrm{mod}}).
\]
Substituting~\eqref{eq:campana-trunc-half} and subtracting $\frac34 h_D(P)$ from both sides gives, for every $(\AAcal, \Delta)$-$S$-Campana point $P \in (A \setminus Z)(F)$ with $[F:k] \le r$,
\begin{equation}\label{eq:campana-outside-Z}
h_D(P) \;\le\; 4\Bigl(\dF(F) + B_{\mathrm{Voj}} + W(S', 1/4, N_{\mathrm{mod}}) + \sum_{i=1}^t \log N_{D_i}\Bigr).
\end{equation}

\emph{Step 3: Global ample comparison.}
By Lemma~\ref{lem:laws}(3) (using base-point-free $\OO_A(m_D D) \otimes \OO_A(-1)$ over $k$), there are explicit constants $m_D \ge 1$ and $N_{\mathrm{cmp}} \in \N_+$ such that
\begin{equation}\label{eq:campana-pn}
h_{\PP^N}(P) \;\le\; m_D\, h_D(P) + 2\log N_{\mathrm{cmp}} \qquad \forall P \in (A \setminus D)(F).
\end{equation}
Combining~\eqref{eq:campana-outside-Z} and~\eqref{eq:campana-pn} establishes~\eqref{eq:campana-bound} for all Campana points outside $Z$.

\emph{Step 4: One-shot elimination of $Z$ and effective enumeration.}
It remains to bound $h_{\PP^N}(P)$ for all $P \in Z(F)$ (in fact, for every $F$-rational point of $Z$). Because $\sigma_0 = 1$, $Z = Z_\Upsilon(e) \subsetneq A$ is the finite union of $\Supp(D)$, the chart complements $A \setminus U_j$, and the loci where $H(\tau)$ is not a local unit for nonzero bounded integer polynomials $H$. Since $\tau$ is regular on $U_0 = A \cap D_+(F_0)$, clearing powers of $F_0$ yields explicit homogeneous forms cutting out each piece; taking products across pieces and adjoining generators of $I_A$ produces explicit homogeneous forms $\sigma = (\sigma_1, \dots, \sigma_m) \subset k[X_0, \dots, X_N]$ cutting out $Z$ inside $\PP^N_k$.

Let $\mathrm{law}_A$ be the certified global subtraction law on $A \times A$ over $k$ from Lemma~\ref{lem:laws}(1). Base-changing $(\sigma, \mathrm{law}_A)$ from $k$ to $F$, both the complexity $g' := g(Z)$ and the absolute coefficient height $H_{\mathrm{eq}}^{\mathrm{abs}} := \sum_i h_{\mathrm{coeff}}^{\mathrm{abs}}(\sigma_i) + \sum_{\alpha, l} h_{\mathrm{coeff}}^{\mathrm{abs}}(\mathrm{law}_{A, \alpha, l})$ are explicitly computable and independent of $F$. By Lemma~\ref{lem:dict} and Theorem~\ref{thm:cosets} applied to $Z \subsetneq A_F$, for every $P \in Z(F)$ one of two alternatives holds:
\begin{itemize}
\item There is an infinite subgroup $H \le A(\bar\Q)$ cut out in bounded degree with $P + H \subseteq Z$. Since $H$ is the $\bar\Q$-point set of a closed algebraic subgroup $\mathcal{H} \subseteq A_{\bar\Q}$ with infinitely many $\bar\Q$-points, Noetherianity forces $\dim \mathcal{H}^\circ \ge 1$. Because $A$ is geometrically simple, $\mathcal{H}^\circ = A_{\bar\Q}$, giving $A(\bar\Q) = P + H \subseteq Z(\bar\Q)$ and contradicting $Z \subsetneq A$.
\item Therefore the second alternative~\eqref{eq:offcut-abs} must hold. Using $[F:\Q] \le r[k:\Q]$ and monotonicity of $d \mapsto \ack(17, g' + d + 5)$,
\begin{equation}\label{eq:campana-on-Z}
h_{\PP^N}(P) \;\le\; \ack(17, g'+5)\, H_{\mathrm{eq}}^{\mathrm{abs}} + \ack\bigl(17, g' + r[k:\Q] + 5\bigr)\bigl(1 + \dF(F)\bigr).
\end{equation}
\end{itemize}
Combining~\eqref{eq:campana-outside-Z}--\eqref{eq:campana-pn} with~\eqref{eq:campana-on-Z} yields~\eqref{eq:campana-bound} with an explicit constant $C_{\mathrm{Camp}}$ and zero exceptional set.

Finally, for $F = k$---or across all $F/k$ with $[F:k] \le r$ and $|\disc(F)| \le D_0$, which form an effectively enumerable finite list via the guaranteed-primitive field enumeration procedure in Step~2 of Lemma~\ref{lem:cw} below---effective Northcott enumerates all finitely many candidates $P \in A(F)$ with $h_{\PP^N}(P) \le C_{\mathrm{Camp}}(1 + \dF(F))$. Discarding $P \in D$ and computing $n_w(P, \DDcal_i)$ directly on the explicit integral model $(\AAcal, \DDcal_i)$ at the finitely many finite places $w \nmid S$ where the reduction of $P$ meets $\DDcal_i$ (including any places over $S' \setminus S$) decides~\eqref{eq:campana-crit} in finite time.
\end{proof}

\subsection{Sharpness of geometric simplicity}\label{subsec:sharp}

\begin{proof}[Proof of Proposition~\ref{prop:sharp}]
Given any two elliptic curves $E_1, E_2$ over $k$ with degree-$2$ covers $\pi_i : E_i \to \PP^1_k$ (e.g.\ the $x$-coordinate projections), composing $\pi_2$ with a suitable automorphism in $\operatorname{PGL}_2(k)$ makes their $4$-point branch loci $B_1, B_2 \subset \PP^1(\bar k)$ disjoint. Form the fiber product $D := E_1 \times_{\PP^1} E_2 = (\pi_1 \times \pi_2)^{-1}(\Delta_{\PP^1}) \subset E_1 \times E_2 = A$.

Because $B_1 \cap B_2 = \emptyset$, at every point $(P_1, P_2) \in D(\bar k)$ at least one of $\pi_1$ or $\pi_2$ is \'etale, so $D$ is smooth (hence reduced and snc; Figure~\ref{fig:sharp}, left). Because $\pi_1 \times \pi_2 : E_1 \times E_2 \to \PP^1 \times \PP^1$ is a finite morphism of degree $4$ and $\OO_{\PP^1 \times \PP^1}(\Delta_{\PP^1}) \cong \OO(1, 1)$ is very ample, the pullback $\OO_A(D) \cong (\pi_1 \times \pi_2)^*\OO(1, 1)$ is ample~\cite{Har77}, with $D^2 = 4 \cdot (\Delta_{\PP^1})^2 = 8$ and intersection degree $2$ on every horizontal and vertical fiber.

Now choose a branch value $b \in B_1$, let $Q_1 \in E_1(\bar k)$ be the unique point with $\pi_1(Q_1) = b$, pick $P_2 \in E_2(\bar k)$ with $\pi_2(P_2) = b$, and pass to a finite extension $F/k$ over which $Q_1, P_2$, and a non-torsion point $R_1 \in E_1(F)$ are all defined (for instance, adjoining a square root of $x_0^3 + a_1 x_0 + b_1$ for large $x_0 \in \Z$). Because $\pi_1$ has ramification index $2$ at $Q_1$, pulling back $\Delta_{\PP^1}|_{\PP^1 \times \{b\}} = [b]$ along $\pi_1$ gives the schematic Cartier-divisor equality
\begin{equation}\label{eq:sharp-tangency}
D|_{E_1 \times \{P_2\}} = 2 \cdot (Q_1, P_2)
\end{equation}
(Figure~\ref{fig:sharp}, right). Given any proper integral model $(\AAcal, \DDcal)$ of $(A, D)$ over $\OO_k$, spreading~\eqref{eq:sharp-tangency} out over $\OO_{F, S}$ after enlarging $S \supseteq M_F^\infty$ by finitely many places of bad reduction (so that $(\AAcal, \DDcal)_{\OO_{F, S}}$ agrees with the smooth product closure model), every point $P = (P_1, P_2) \in ((E_1 \times \{P_2\}) \setminus D)(F)$ satisfies $n_w(P, \DDcal) = 2\, n_w(P_1, \mathcal{Q}_1) \in 2\Z_{\ge 0}$ for all finite $w \nmid S$. Hence all infinitely many points $(n R_1, P_2)$ ($n \in \Z$, $n R_1 \neq Q_1$) are strong $(\AAcal, \frac12 D)$-$S$-Campana points of weight $2$, forming a Zariski-dense subset of unbounded height on $E_1 \times \{P_2\} \subsetneq A$.
\end{proof}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[font=\scriptsize]
  \begin{scope}[xshift=0cm]
    \node[font=\bfseries\small, anchor=south] at (2.15, 3.60) {Base $\PP^1 \times \PP^1$ (disjoint branch loci)};
    \draw[draw=black!65, line width=0.6pt] (0,0) rectangle (4.3,3.4);

    \draw[blue!55!black, line width=1.5pt] (0.15, 0.12) -- (4.15, 3.28);
    \node[text=blue!55!black, anchor=south east, rotate=38] at (3.40, 2.75) {$\Delta_{\PP^1}$};

    \draw[red!72!black, densely dashed, line width=1.05pt] (0, 1.40) -- (4.3, 1.40);
    \node[text=red!72!black, anchor=west] at (0.12, 1.62) {$\PP^1 \times \{b\}$};

    \foreach \x in {0.72, 1.65, 2.80, 3.65} {
      \fill[blue!65!black] (\x, 0) circle (2.3pt);
    }
    \draw[blue!55!black, dotted, line width=0.65pt] (1.65, 0) -- (1.65, 1.40);
    \node[diamond, fill=white, draw=red!78!black, line width=1.05pt, inner sep=1.9pt] at (1.65, 1.40) {};
    \node[anchor=north, text=blue!65!black] at (1.42, -0.10) {$b \in B_1$};
    \node[anchor=north, text=blue!65!black] at (3.38, -0.10) {$B_1$ ($\pi_1$ ram.)};

    \foreach \y in {0.42, 1.00, 2.05, 2.90} {
      \fill[orange!85!black] (-0.07,\y-0.07) rectangle (0.07,\y+0.07);
    }
    \node[rotate=90, anchor=south, text=orange!78!black] at (-0.24, 1.70) {$B_2$ ($\pi_2$ ramified)};

    \node[fill=white, draw=black!35, rounded corners=1.5pt, inner sep=2.0pt, font=\tiny, scale=0.84, text=black!82, align=left, anchor=south east] at (4.16, 0.18)
      {$B_1 \cap B_2 = \emptyset \implies$\\[-1pt]
       at least one $\pi_i$ \'etale\\[-1pt]
       at every point of $D$};
  \end{scope}

  \draw[{Latex[length=2.7mm, width=2.0mm]}-, line width=1.15pt, black!75] (4.70, 1.70) -- (5.95, 1.70);
  \node[anchor=south, font=\scriptsize] at (5.325, 1.80) {$\pi_1 \times \pi_2$};
  \node[anchor=north, font=\tiny, text=black!65] at (5.325, 1.60) {deg $4$};

  \begin{scope}[xshift=6.35cm]
    \node[font=\bfseries\small, anchor=south] at (2.45, 3.60) {Surface $E_1 \times E_2$ (order-$2$ tangency)};
    \draw[draw=black!65, line width=0.6pt] (0,0) rectangle (4.9,3.4);

    \draw[red!72!black, densely dashed, line width=1.15pt] (0.12, 1.40) -- (4.78, 1.40);
    \node[anchor=south east, text=red!72!black] at (4.76, 1.48) {$E_1 \times \{P_2\}$};

    \draw[green!40!black, line width=1.9pt]
      plot[smooth, tension=0.75] coordinates {(0.30, 3.12) (0.76, 1.78) (1.32, 1.40) (1.88, 1.80) (2.32, 3.12)};
    \node[text=green!36!black, anchor=west] at (2.48, 2.96) {$D = E_1 \times_{\PP^1} E_2$};

    \fill[black] (1.32, 1.40) circle (3.0pt);
    \node[anchor=south, font=\tiny, text=black] at (1.32, 2.04) {$(Q_1, P_2)$};
    \draw[-{Latex[length=1.4mm]}, black!65, line width=0.55pt] (1.32, 2.02) -- (1.32, 1.52);
    \node[anchor=north west, font=\tiny, text=black!85] at (0.14, 1.20) {$D|_{E_1 \times \{P_2\}} = 2(Q_1, P_2)$};

    \foreach \x in {0.42, 0.85, 2.35, 2.98, 3.62, 4.26} {
      \filldraw[fill=white, draw=red!78!black, line width=1.05pt] (\x, 1.40) circle (2.6pt);
    }
    \node[text=red!75!black, anchor=north east, font=\tiny, align=right] at (4.76, 0.86)
      {$(n R_1, P_2)$ ($\circ$): $n_w \in 2\Z_{\ge 0}$\\[-1pt]unbounded height, $m = 2$};

    \node[anchor=north, text=black!70] at (2.45, -0.10) {$E_1$};
    \node[rotate=90, anchor=north, text=black!70] at (5.02, 1.70) {$E_2$};
  \end{scope}
\end{tikzpicture}
\caption{Geometric mechanism of Proposition~\ref{prop:sharp}. Left: choosing disjoint branch loci $B_1 \cap B_2 = \emptyset$ on $\PP^1$ makes the pullback $D = (\pi_1 \times \pi_2)^{-1}(\Delta_{\PP^1})$ smooth and ample ($D^2 = 8$). Right: over $b \in B_1$, the solid curve $D$ is tangent of order $2$ to the dashed translate $E_1 \times \{P_2\}$ at the solid dot $(Q_1, P_2)$, forcing every local intersection multiplicity $n_w((nR_1, P_2), \DDcal)$ at every finite place outside the enlarged set $S$ to be even and producing infinitely many strong $m=2$ Campana points (hollow circles) of unbounded height.}
\label{fig:sharp}
\end{figure}

\begin{remark}[Structural contrast with ordinary $S$-integrality]\label{rem:contrast-fs}
For ordinary $S$-integral points ($m_i = \infty$, Theorem~\ref{thm:fs}), Lemma~\ref{lem:logres} passes on each blowup to the \emph{reduced} total transform $\widetilde{D} = (\pi^* D_{\mathrm{red}})_{\mathrm{red}}$, where every exceptional divisor enters $K_{\widetilde{A}} + \widetilde{D}$ with positive coefficient $a_i + 1 \ge 2$, yielding a positive discrepancy ratio $\delta > 0$ that enables recursion on arbitrary translates $x + B$. For finite weights $m_i \ge 2$, non-reduced restrictions such as $D|_{x+B} = 2 D'$ force every local intersection multiplicity along $x + B$ to be even, making the weight-$2$ Campana condition vacuous along $x + B$. When $A$ is geometrically simple, no proper positive-dimensional abelian subvarieties exist and Theorem~\ref{thm:cosets} eliminates $Z$ in one step.
\end{remark}

\FloatBarrier
\section{Purely Arithmetic Effective Faltings--Siegel Bounds}\label{sec:fs}

In this section we prove Theorem~\ref{thm:fs} independently of Yamanoi's hyperbolicity theorem~\cite{Yam22} and Nevanlinna theory.

\subsection{Reduced ample reduction, algorithmic log resolution, and top-level bound}\label{subsec:logres}

\begin{lemma}[Reduced ample reduction and discrepancy bigness]\label{lem:logres}
Let $A$ be an abelian variety of dimension $n_A \ge 1$ over $k$, and let $D = \sum_{j=1}^t c_j D_j$ ($c_j \ge 1$) be an effective ample divisor on $A$.
\begin{enumerate}[label=(\arabic*)]
\item The reduced divisor $D_{\mathrm{red}} := \sum_{j=1}^t D_j$ is ample on $A$, has the same support as $D$, and satisfies $D_{\mathrm{red}} \le D \le c_{\max} D_{\mathrm{red}}$, where $c_{\max} := \max_j c_j \ge 1$.
\item There is an explicit algorithmic embedded log resolution $\pi : \widetilde{A} \to A$ over $k$, realized as a finite composition of blowups along smooth centers contained in $\Supp(D_{\mathrm{red}})$ (each of codimension at least $2$), such that $\widetilde{A}$ is smooth projective and $\widetilde{D} := (\pi^* D_{\mathrm{red}})_{\mathrm{red}}$ is a simple normal crossings divisor. (If $D_{\mathrm{red}}$ is already snc---in particular whenever $n_A = 1$---take $\pi = \mathrm{id}$.)
\item Write $K_{\widetilde{A}} = \operatorname{div}(\pi^*\omega_A) = \sum_i a_i E_i$ (for a nowhere-vanishing invariant top form $\omega_A \in H^0(A, \Omega_A^{n_A})$) and $\pi^* D_{\mathrm{red}} = \widetilde{D}_{\mathrm{strict}} + \sum_i \mu_i E_i$, where $E_i$ are the exceptional prime divisors. Then $a_i \ge 1$ for all $i$, and setting the positive rational number
\[
\delta := \min\!\left(1,\ \min_{\mu_i > 0} \frac{a_i + 1}{\mu_i}\right) = \frac{p}{q} \in \Q_{>0} \qquad (p, q \in \Z_{\ge 1},\ \delta = 1 \text{ if no } E_i),
\]
the integral Cartier divisor $E_{\mathrm{eff}} := q(K_{\widetilde{A}} + \widetilde{D}) - p(\pi^* D_{\mathrm{red}})$ is effective with $\Supp(E_{\mathrm{eff}}) \subseteq \pi^{-1}(\Supp(D))$, and $A_{\mathrm{big}} := \pi^* D_{\mathrm{red}}$ is big and effective.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) On an abelian variety, an effective divisor $E$ is ample if and only if $K(\OO_A(E))^\circ = \{0\}$~\cite[\S6, \S17]{Mum70}, and $K(\OO_A(E))^\circ = \Stab^\circ(E)$: for any $x \notin \Supp(E)$, $(t_x^*\OO_A(E))|_{K^\circ} \in \Pic^0(K^\circ)$ has a nonzero section, hence is trivial and nowhere vanishing on $x + K^\circ$, so $K^\circ$ stabilizes $\Supp(E)$ and hence $E$. Connectedness implies that $\Stab^\circ(D_{\mathrm{red}})$ fixes each component $D_j$, so $\Stab^\circ(D_{\mathrm{red}}) \subseteq \Stab^\circ(D) = \{0\}$ and $D_{\mathrm{red}}$ is ample.

(2) In characteristic $0$, canonical algorithmic embedded desingularization~\cite{Vil89, BM97} explicitly constructs $\pi : \widetilde{A} \to A$ over $k$ by blowing up smooth centers inside the non-snc locus of the strict and total transforms of $D_{\mathrm{red}}$ (all of codimension $c \ge 2$ inside $\Supp(D_{\mathrm{red}})$), yielding an explicit embedding $\widetilde{A} \hookrightarrow \PP^{N'}_k$ and ideals for every $E_i$ and $\widetilde{D}_{\mathrm{strict}}$.

(3) Since $\operatorname{div}(\omega_A) = 0$ and each blowup along a smooth center of codimension $c \ge 2$ adds $(c-1) \ge 1$ times the new exceptional divisor to the canonical divisor, induction gives $K_{\widetilde{A}} = \sum_i a_i E_i$ with $a_i \ge 1$. Since $\widetilde{D} = \widetilde{D}_{\mathrm{strict}} + \sum_{\mu_i > 0} E_i$,
\[
E_{\mathrm{eff}} = (q-p)\widetilde{D}_{\mathrm{strict}} + \sum_{\mu_i > 0}\bigl(q(a_i+1) - p\mu_i\bigr) E_i + \sum_{\mu_i = 0} q a_i E_i
\]
is effective and supported in $\pi^{-1}(\Supp(D))$ by definition of $\delta = p/q$. Finally, $\pi$ is birational and $D_{\mathrm{red}}$ is ample, so $H^0(\widetilde{A}, m\pi^*D_{\mathrm{red}}) \cong H^0(A, mD_{\mathrm{red}})$ grows like $\Theta(m^{n_A})$, making $A_{\mathrm{big}}$ big and effective.
\end{proof}

\begin{proposition}[Top-level effective Vojta bound outside an explicit proper closed locus]\label{prop:top}
Based on Theorem~\ref{thm:vojta} of~\cite{Alp26}, in the setting of Theorem~\ref{thm:fs}, there exist an explicitly computable proper closed subset $Z_{\mathrm{top}} \subsetneq A$ over $k$ and an explicitly computable constant $C_{\mathrm{top}} = C_{\mathrm{top}}(A, D, \MMcal, k, S) > 0$ such that every $P \in (A \setminus D)(\OO_{k, S}; \MMcal)$ with $P \notin Z_{\mathrm{top}}$ satisfies $h_D(P) \le C_{\mathrm{top}}$.
\end{proposition}

\begin{proof}
Apply Lemma~\ref{lem:logres} to obtain $\pi : \widetilde{A} \to A$, $K_{\widetilde{A}}$, $\widetilde{D}$, $A_{\mathrm{big}} = \pi^* D_{\mathrm{red}}$, and $\delta = p/q \in (0, 1]$, and fix $\varepsilon := \min(\delta/2, 1/2) \in (0, 1)$.

\emph{Step 1: Presentation, modulus, and lower bound for $E_{\mathrm{eff}}$.}
Apply Lemma~\ref{lem:present} to $(\widetilde{A}, K_{\widetilde{A}}, \widetilde{D}, A_{\mathrm{big}})$ over $k$ (with $\sigma_0 = 1$) to obtain a presentation $\Upsilon$ of size $g$, chart-rule integer $M_0$, chart local heights $(l_K, l_{\widetilde{D}}, l_{A_{\mathrm{big}}})$, and common modulus $N_{\mathrm{mod}}$ at level $G(g)!$. On each chart $U_i$, writing $\kappa_i, h_i, \alpha_i$ for the chart equations of $K_{\widetilde{A}}, \widetilde{D}, A_{\mathrm{big}}$, the effective divisor $E_{\mathrm{eff}} = q(K_{\widetilde{A}} + \widetilde{D}) - p A_{\mathrm{big}}$ has regular local equation $e_i = \kappa_i^q h_i^q / \alpha_i^p = \Phi_i(t_i) \in k[t_i]$. Evaluating $\Phi_i$ at $M_* = M_0$ via Section~\ref{subsec:norm}(4) yields an explicit $N_E = \lcm_i N_{E,i} \in \N_+$ such that on the common least chart $i(\widetilde{P}, w)$, $q l_K(\widetilde{P}, w) + q l_{\widetilde{D}}(\widetilde{P}, w) - p l_{A_{\mathrm{big}}}(\widetilde{P}, w) = -\log\nw{e_i(\widetilde{P})} \ge -\log\bw(N_E)$ for all $\widetilde{P} \in (\widetilde{A} \setminus \pi^{-1}(\Supp D))(k)$ and $w \in M_k$. Summing over $w$ via~\eqref{eq:globalsum} and dividing by $q[k:\Q]$ yields $C_E := \frac{2}{q}\log N_E$ with
\begin{equation}\label{eq:top-lower}
h_{l_K}(\widetilde{P}) + h_{l_{\widetilde{D}}}(\widetilde{P}) \;\ge\; \delta\, h_{l_{A_{\mathrm{big}}}}(\widetilde{P}) - C_E.
\end{equation}

\emph{Step 2: Integrality transport and $S'$-enlargement.}
Because all blowup centers lie in $\Supp(D)$, $\pi$ is an isomorphism off $\pi^{-1}(\Supp(D))$, so every $P \in (A \setminus D)(\OO_{k, S}; \MMcal)$ lifts uniquely to $\widetilde{P} = \pi^{-1}(P) \in (\widetilde{A} \setminus \pi^{-1}(\Supp D))(k)$. Represent $\pi : \widetilde{A} \to A \subset \PP^N_k$ by finitely many homogeneous polynomial tuples $\Phi^{(s)} = (\Phi^{(s)}_0, \dots, \Phi^{(s)}_N)$ on $\widetilde{A} \subset \PP^{N'}_k$, and let $\mathcal{H}_D$, $\widetilde{\mathcal{H}}$ generate the homogeneous ideals of $D_{\mathrm{red}}$, $\widetilde{D}$. By Hilbert's Nullstellensatz in $k[Y_0, \dots, Y_{N'}]$, compute explicit polynomial certificates over $k$ for base-locus-freeness ($Y_\ell^{e_1} \equiv \sum_{s,b} C_{\ell, s, b} \Phi^{(s)}_b \pmod{I_{\widetilde{A}}}$) and preimage support ($(G(\Phi^{(s)}))^{e_2} \equiv \sum_{\widetilde{H} \in \widetilde{\mathcal{H}}} B_{s, G, \widetilde{H}} \widetilde{H} \pmod{I_{\widetilde{A}}}$ for all $G \in \mathcal{H}_D$). Form an explicit finite enlargement $S' \supseteq S$ containing $S_{\mathrm{bad}}$ from Lemma~\ref{lem:enlarge}(1), all finite places where the model or local-allowance presentation $\MMcal$ differs from the Zariski-closure integrality condition in $\PP^N_{\OO_{k, S}}$ (in mode~(b), including all finite places where $c_v > 0$ as well as all finite places where the supplied algebraic Weil function $\lambda_{D, v}$ differs from the projective Zariski-closure normalization), and all primes dividing coefficient denominators of $\Phi^{(s)}, C_{\ell, s, b}, B_{s, G, \widetilde{H}}$. At any finite $w \notin S'$, primitive $w$-integral coordinates of $\widetilde{P}$ map via some $\Phi^{(s)}$ to primitive $w$-integral coordinates of $P$, so $\widetilde{H}(\widetilde{P}) \equiv 0 \pmod{\mathfrak{p}_w}$ for all $\widetilde{H} \in \widetilde{\mathcal{H}}$ would contradict $S$-integrality of $P$. Hence Lemma~\ref{lem:enlarge}(1) gives $N^{(1)}_{S', l_{\widetilde{D}}}(\widetilde{P}) = 0$.

\emph{Step 3: Vojta bound and proper projection.}
Set $B_{\mathrm{Voj}} := \mathcal{T}(g + [k:\Q], \lfloor \varepsilon^{-1} \rfloor)$ and $e_{\mathrm{top}} := \max(G(g), B_{\mathrm{Voj}})$. For $\widetilde{P} \notin \widetilde{Z} := Z_\Upsilon(e_{\mathrm{top}})$, Theorem~\ref{thm:vojta}(1) (with $r = 1$, $F = k$), \eqref{eq:top-lower}, and $\delta - \varepsilon \ge \delta/2 > 0$ yield
\[
h_{l_{A_{\mathrm{big}}}}(\widetilde{P}) \;\le\; \frac{2}{\delta}\bigl(C_E + \dF(k) + B_{\mathrm{Voj}} + W(S', \varepsilon, N_{\mathrm{mod}})\bigr).
\]
Computing transition-unit certificates on chart overlaps $U_i \cap \pi^{-1}(V_j)$ between $A_{\mathrm{big}} = \pi^* D_{\mathrm{red}}$ and $D_{\mathrm{red}}$ transfers $h_{l_{A_{\mathrm{big}}}}(\widetilde{P})$ to $h_{D_{\mathrm{red}}}(P)$ via Lemma~\ref{lem:transfer}, and expressing the effective divisor $c_{\max} D_{\mathrm{red}} - D$ (supported in $\Supp(D)$) on charts of $A$ bounds $h_D(P) \le c_{\max} h_{D_{\mathrm{red}}}(P) + 2\log N_{\mathrm{red}}$, giving an explicit $C_{\mathrm{top}}$. Finally, since $\pi$ is proper and birational and $\widetilde{Z} \subsetneq \widetilde{A}$ is proper closed, $Z_{\mathrm{top}} := \pi(\widetilde{Z}) \subsetneq A$ is a proper closed subset explicitly computable by elimination from the graph of $\pi$~\cite{CLO15, GP08}.
\end{proof}

\subsection{Certified \texorpdfstring{$\mathrm{ACF}_0$}{ACF0} listing of bounded-degree subgroups and Poincar\'e complements}\label{subsec:subgroups}

\begin{lemma}[Certified subgroup listing, stabilizers, and Poincar\'e complements]\label{lem:subgroups}
Let $A \hookrightarrow \PP^N_F$ be an explicitly presented abelian variety of dimension $n_A \ge 1$ over $F$, equipped with certified global subtraction laws $\mathrm{law}_A$ (Lemma~\ref{lem:laws}).
\begin{enumerate}[label=(\arabic*)]
\item \emph{(Finite listing of $\mathcal{C}_e$)} For every integer $e \ge 1$, the set
\[
\mathcal{C}_e := \bigl\{\text{algebraic subgroups } H \subset A_{\bar F} : H = Z_{\PP^N}(\tau) \text{ for homogeneous forms } \tau \text{ over } \bar F \text{ of degree} \le e\bigr\}
\]
is finite, and there is a terminating algorithm outputting an explicit finite extension $F_e/F$ together with homogeneous defining ideals for every $H \in \mathcal{C}_e$ and for the identity component $H^\circ$ of every positive-dimensional $H \in \mathcal{C}_e$.
\item \emph{(Candidate list for Theorem~\ref{thm:cosets})} Setting $\mathcal{B}_e := \{H^\circ : H \in \mathcal{C}_e,\ \dim H \ge 1\}$ (with $\bar F = \bar\Q$ for embedded $F \subset \bar\Q$), for every infinite subgroup $H \le A(\bar\Q)$ whose image in $\PP^N_{\bar\Q}$ is the common zero set of homogeneous forms $\tau$ over $\bar\Q$ of degree at most $e$, the closed algebraic subgroup $\mathcal{H} := Z_{\PP^N}(\tau) \subset A_{\bar\Q}$ lies in $\mathcal{C}_e$ and $B_H := \mathcal{H}^\circ$ lies in $\mathcal{B}_e$.
\item \emph{(Effective $Y_{B'}$ and $\Stab^\circ(Y)$)} For any closed $Y \subseteq A$ over $F$ and any $B' \in \mathcal{B}_e$, both $Y_{B'} := \{y \in Y : y + B' \subseteq Y\}$ and $\Stab(Y) := \{a \in A : a + Y = Y\}$ (together with $\Stab^\circ(Y)$) are effectively computable closed subvarieties of $A$.
\item \emph{(Effective Poincar\'e complement)} Given any proper positive-dimensional abelian subvariety $B \subsetneq A$ over $F$, there is a terminating algorithm computing a finite extension $F'/F$, an abelian subvariety $B^\perp \subset A_{F'}$ of dimension $n_A - \dim B$ with $B \cap B^\perp$ finite (hence $B + B^\perp = A$), and the exact degree $d_\mu := |B \cap B^\perp| \ge 1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Put $V_e := H^0(\PP^N, \OO(e))$. Multiplying forms of degree $< e$ by monomials of degree $e - d$ preserves projective zero loci, so $H \mapsto W^{\mathrm{sat}}(H) := \{f \in V_e : f|_{H(\bar F)} = 0\}$ bijects $\mathcal{C}_e$ onto $G_e(\bar F)$, where $G_e := \bigsqcup_{m=0}^{\dim V_e} G_{e, m}$ and $G_{e, m} \subseteq \Gr(m, V_e)$ consists of $m$-dimensional subspaces $W \subseteq V_e$ satisfying two explicit first-order $\mathrm{ACF}_0$ formulas over $F$:
\begin{itemize}
\item \emph{radical saturation in degree $e$:} $\forall f \in V_e,\ \bigl((\forall x \neq 0,\ (\forall g \in W,\, g(x) = 0) \implies f(x) = 0) \iff f \in W\bigr)$;
\item \emph{subgroup closure (encoding definedness of $\mathrm{law}_A$):} $O \in Z(W)$, $Z(W) \subseteq A$, and for all $x, y \in Z(W)$,
\[
\bigvee_{\alpha=1}^n \Bigl(\Bigl(\bigvee_{l=0}^N \mathrm{law}_{A, \alpha, l}(x, y) \neq 0\Bigr) \wedge \bigwedge_{f \in \mathrm{basis}(W)} f\bigl(\mathrm{law}_{A, \alpha}(x, y)\bigr) = 0\Bigr).
\]
\end{itemize}
(Requiring $\bigvee_l \mathrm{law}_{A, \alpha, l}(x, y) \neq 0$ prevents a base point of law $\alpha$ from outputting the zero vector and vacuously satisfying all $f \in W$.) By Chevalley's theorem, $G_e$ is constructible over $F$.

To see purely algebraically that $G_e$ is finite, suppose for contradiction that $G_e(\bar F)$ is infinite. Then some $G_{e, m}$ contains an irreducible locally closed subvariety $T$ over $\bar F$ of dimension $\ge 1$. Let $\mathcal{H} \subset A_{\bar F} \times_{\bar F} T$ be the reduced closed subscheme of the universal incidence locus cut out by the tautological subbundle $W_t \subset V_e$, so that the set-theoretic fiber of $\mathcal{H}$ over every $t \in T(\bar F)$ is the closed algebraic subgroup $H_t := Z(W_t) \subset A_{\bar F}$. Since $\operatorname{char}(\bar F) = 0$ and $\mathcal{H}$ is reduced, its generic fiber over $\bar F(T)$ is geometrically reduced; by generic flatness and spreading out, shrink $T$ to a nonempty smooth connected affine open $U \subseteq T$ over which $\mathcal{H}_U \to U$ is flat with geometrically reduced fibers. Then $\mathcal{H}_U \times_U \mathcal{H}_U \to U$ is flat over the integral base $U$ with reduced generic fiber, hence reduced; because its closed points are Zariski-dense and every closed fiber $H_t$ is a subgroup of $A(\bar F)$, the subtraction morphism $\delta \times \mathrm{id}_U$ maps $\mathcal{H}_U \times_U \mathcal{H}_U$ into $\mathcal{H}_U$ and $O \times U \subset \mathcal{H}_U$. Thus $\mathcal{H}_U \to U$ is a flat proper $U$-subgroup scheme of $A_{\bar F} \times_{\bar F} U$. By Cartier's theorem in characteristic $0$, every fiber $(\mathcal{H}_U)_u$ ($u \in U$) is a group scheme of finite type over the characteristic-$0$ field $\kappa(u)$, hence smooth; being flat and of finite presentation with smooth fibers, $\mathcal{H}_U \to U$ is smooth and proper. Since every component of a fiber $H_t$ is a translate of $H_t^\circ$, the fiber dimension $b := \dim H_t = \dim_{(O, t)} H_t$ is constant along the connected identity section $O \times U$. Taking the Stein factorization $\mathcal{H}_U \xrightarrow{g} \widetilde{U} \xrightarrow{h} U$~\cite[Cor.~III.11.5]{Har77} (where $g$ has connected fibers and $\widetilde{U}$ is reduced) and shrinking $U$ to a nonempty open over which $h$ is finite \'etale of constant degree $d \ge 1$ makes the number of connected components $d = |H_t / H_t^\circ|$ constant for all $t \in U(\bar F)$.

Now let $M \ge 1$ be any integer divisible by $d$. For each $t \in U(\bar F)$, $H_t^\circ$ is an abelian variety of dimension $b$, so multiplication by $M$ on $H_t^\circ(\bar F)$ is surjective with kernel of order $M^{2b}$~\cite[\S6]{Mum70}, while $[M]$ annihilates the finite group $H_t(\bar F)/H_t^\circ(\bar F)$ of order $d$. Applying the snake lemma to $[M]$ on $0 \to H_t^\circ(\bar F) \to H_t(\bar F) \to H_t(\bar F)/H_t^\circ(\bar F) \to 0$ yields $|H_t[M](\bar F)| = d \cdot M^{2b}$ for all $t \in U(\bar F)$. On the other hand, $A[M](\bar F)$ is finite of order $M^{2n_A}$~\cite[\S6]{Mum70}, and for each $P \in A[M](\bar F)$ the locus $U_P := \{t \in U(\bar F) : (P, t) \in \mathcal{H}_U\}$ is Zariski-closed in the irreducible variety $U$. Choosing $t_1 \in U(\bar F)$ outside all proper $U_P \subsetneq U$ forces $H_{t_1}[M](\bar F) \subseteq H_t[M](\bar F)$ for all $t \in U(\bar F)$; equality of the common finite cardinality $d \cdot M^{2b}$ then gives $H_t[M](\bar F) = H_{t_0}[M](\bar F)$ for all $t \in U(\bar F)$ and a fixed base point $t_0 \in U(\bar F)$. Finally, for each $t \in U(\bar F)$, the Zariski closure $K_t := \overline{\bigcup_{d \mid M} H_t[M](\bar F)} \subseteq H_t$ is a closed (hence smooth) algebraic subgroup with $c := \dim K_t^\circ \le b$ and $d' := |K_t / K_t^\circ|$; applying the same snake-lemma count at $M = j \cdot \lcm(d, d')$ ($j \ge 1$) yields $d \cdot M^{2b} = |H_t[M](\bar F)| = |K_t[M](\bar F)| = d' \cdot M^{2c}$ for all $j \ge 1$, forcing $c = b$ and $d' = d$, hence $K_t^\circ = H_t^\circ$ and $K_t = H_t$. Thus $H_t = H_{t_0}$ and (by radical saturation in degree $e$) $W_t = W^{\mathrm{sat}}(H_t) = W_{t_0}$ for all $t \in U(\bar F)$, contradicting $\dim U \ge 1$. Hence $G_e$ is finite.

Effective $\mathrm{ACF}_0$ quantifier elimination~\cite{Hei83, BPR06} converts the conditions on each Grassmannian chart into a quantifier-free Boolean combination of equations and inequations over $F$. Retaining all inequations via Rabinowitsch's trick ($g \neq 0 \leftrightarrow \exists t,\, tg - 1 = 0$), solving each resulting $0$-dimensional system over $\bar F$, and deduplicating across charts produces $\mathcal{C}_e$ over an explicit finite extension $F_e/F$; primary decomposition~\cite{GTZ88, GP08} extracts the unique component $H^\circ$ through $O$ (geometrically irreducible over $F_e$ since $O \in A(F)$ is Galois-fixed).

(2) Because $\mathcal{H} := Z_{\PP^N}(\tau) \subset A_{\bar\Q}$ has $\mathcal{H}(\bar\Q) = H$ an infinite subgroup of $A(\bar\Q)$, $\mathcal{H}$ is a positive-dimensional closed algebraic subgroup in $\mathcal{C}_e$, hence $B_H := \mathcal{H}^\circ \in \mathcal{B}_e$.

(3) Since translation $y \mapsto a + y = a - (O - y)$ is an automorphism of $A$, $a + Y \subseteq Y \iff a + Y = Y$ by Noetherianity. Thus $Y_{B'}$ and $\Stab(Y)$ are closed and first-order definable via $\mathrm{law}_A$; effective $\mathrm{ACF}_0$ QE outputs a disjunctive normal form $\bigcup_\alpha (V(I_\alpha) \setminus V(q_\alpha))$, and because the locus is closed, Gr\"obner saturation and radical extraction in characteristic $0$~\cite{GTZ88, GP08, CLO15} compute the exact reduced homogeneous ideal $I(Z) = \sqrt{\bigcap_\alpha (I_\alpha : q_\alpha^\infty)}$. Primary decomposition extracts $\Stab^\circ(Y)$ as the unique component through $O$.

(4) Dovetail over $e = 1, 2, \dots$, computing $\mathcal{B}_e$ by~(1) and testing via Hilbert polynomials whether $\dim B' = n_A - \dim B$ and $\dim(B \cap B') = 0$. By Poincar\'e's complete reducibility theorem~\cite[\S19]{Mum70}, a complement $B^\perp$ exists and is cut out in some finite degree $e_0$, so the search halts over an explicit finite $F'/F$; solving the $0$-dimensional system $B \cap B^\perp$ over $\bar F$ computes $d_\mu = |B \cap B^\perp|$.
\end{proof}

\newpage
\subsection{Effective Chevalley--Weil for the Poincar\'e isogeny}\label{subsec:cw}

\begin{lemma}[Effective Chevalley--Weil for $\mu : B \times B^\perp \to A$]\label{lem:cw}
Let $A, B, B^\perp \hookrightarrow \PP^N_F$ be explicitly presented abelian varieties over $F$ with $B + B^\perp = A$ and finite intersection $G := B \cap B^\perp$ of known order $d_\mu := |G| \ge 1$, and let $\mu : B \times B^\perp \to A$, $(b, c) \mapsto b + c$, be the addition isogeny. Given any finite set $S \subset M_F$ containing $M_F^\infty$, there is a terminating algorithm computing an explicit finite list of embedded subextensions $L_1, \dots, L_s \subset \bar F$ of $F$ such that for every $P \in A(F)$ and every $(b, c) \in \mu^{-1}(P) \subset (B \times B^\perp)(\bar F)$, we have $(b, c) \in (B \times B^\perp)(L_i)$ for some $i \in \{1, \dots, s\}$ (cf.~\cite{CW32}).
\end{lemma}

\begin{proof}
\emph{Step 1: Certified smooth LCI models and \'etale morphism over $\OO_{F, T}$.}
Let $F_1, \dots, F_m \in F[X_0, \dots, X_N]$ be homogeneous generators of $I_A$. On each affine chart $D_+(X_a) \subset \PP^N_F$ with coordinates $u_1, \dots, u_N$ and affine dehomogenizations $f_1, \dots, f_m \in F[u_1, \dots, u_N]$ of $F_1, \dots, F_m$, since $A$ is smooth of codimension $c := N - n_A$ over $F$, compute a finite cover of $A \cap D_+(X_a)$ by distinguished opens $D(g_\alpha)$ ($g_\alpha \in F[u_1, \dots, u_N]$) with explicit polynomial certificates in $F[u_1, \dots, u_N]$ witnessing: (i) $c$ equations $f_{\alpha, 1}, \dots, f_{\alpha, c} \in \{f_1, \dots, f_m\}$ whose $c \times c$ Jacobian minor $M_\alpha$ satisfies $M_\alpha v_\alpha - g_\alpha^{e_\alpha} \in (f_{\alpha, 1}, \dots, f_{\alpha, c})$ for an explicit witness $v_\alpha \in F[u_1, \dots, u_N]$; (ii) \emph{exact local complete-intersection generation in $F[u_1, \dots, u_N]$} (not merely modulo $I_A$), namely $g_\alpha^{e'_\alpha} f_k = \sum_{r=1}^c h_{\alpha, k, r} f_{\alpha, r}$ for all remaining generators $f_k$; and (iii) the cover identity $1 = \sum_\alpha c_\alpha g_\alpha + \sum_k d_k f_k$. Compute identical smooth LCI cover certificates for $B$ and $B^\perp$.

From $\mathrm{law}_A$ (Lemma~\ref{lem:laws}(1)), form the bihomogeneous tuples
\[
\mu_{\alpha_1, \alpha_2}(X, Y) := \mathrm{law}_{A, \alpha_2}\bigl(X,\ \mathrm{law}_{A, \alpha_1}(O, Y)\bigr)
\]
representing $b + c = b - (O - c)$ on $B \times B^\perp$. Re-indexing as $\mu_j = (\mu_{j,0}, \dots, \mu_{j,N})$ and putting $J := I_B(X) + I_{B^\perp}(Y)$, compute explicit Gr\"obner certificates over $F$ witnessing base-locus-freeness, patch agreement, and landing in $A$:
\[
(X_0, \dots, X_N)^M (Y_0, \dots, Y_N)^M \subseteq J + (\mu_{j, l}), \quad
\mu_{j, l}\mu_{j', l'} - \mu_{j, l'}\mu_{j', l} \in J, \quad
F_k(\mu_j) \in J,
\]
together with \'etaleness (on a refinement of product LCI charts of $B \times B^\perp$ and $\mu$-preimages of LCI charts of $A$, the $n_A \times n_A$ Jacobian determinant $\det(d\mu)$ is a unit).

Define $T \subset M_F$ to contain $S$ (including $M_F^\infty$), all finite places dividing $d_\mu$, and all finite places dividing any coefficient denominator of the defining equations of $A, B, B^\perp$, the tuples $\mu_j$, or any certificate above. Over $\OO_{F, T}$, the cleared closed subschemes $\AAcal, \BBcal, \BBcal^\perp \subset \PP^N_{\OO_{F, T}}$ are standard smooth complete intersections on every $D(g_\alpha)$~\cite[Thm.~17.12.1, Cor.~17.12.2]{EGA44}, \cite[\S2.2, Prop.~7]{BLR90}, hence flat, smooth, and proper over $\OO_{F, T}$; and $\mu : \BBcal \times_{\OO_{F, T}} \BBcal^\perp \to \AAcal$ is proper and \'etale (hence quasi-finite), so by the proper-and-quasi-finite criterion~\cite[Thm.~8.11.1]{EGA43} it is \emph{finite \'etale}. Because $\AAcal$ is flat over the integral base $\Spec\OO_{F, T}$ with geometrically integral generic fiber $A$, $\AAcal$ is integral and hence connected, so the locally constant fiber degree of $\mu$ equals $d_\mu$ everywhere.

\emph{Step 2: Serre's local different bound and guaranteed-primitive Minkowski enumeration.}
By properness of $\AAcal$, any $P \in A(F)$ extends uniquely to $\mathcal{P} : \Spec\OO_{F, T} \to \AAcal$, so $\mu^{-1}(\mathcal{P})$ is finite \'etale of degree $d_\mu$ over $\OO_{F, T}$. Hence every $(b, c) \in \mu^{-1}(P)$ is defined over an extension $L/F$ of degree $n := [L:F] \le d_\mu$ unramified outside $T$. For each finite prime $\mathfrak{p} \in T$ over $p$ with ramification index $e(\mathfrak{p}|p)$, write $\mathfrak{p}\OO_L = \prod_{i=1}^h \mathfrak{P}_i^{e_i}$ ($\sum f_i e_i = n$). By Serre's local different bound~\cite[Ch.~III, \S6, Prop.~13 and Remark~1]{Ser79} (valid for Galois and non-Galois $L/F$), $v_{\mathfrak{P}_i}(\mathfrak{D}_{L_{\mathfrak{P}_i}/F_{\mathfrak{p}}}) \le e_i - 1 + e_i e(\mathfrak{p}|p) v_p(e_i)$, so taking norms gives
\[
v_{\mathfrak{p}}(\mathfrak{d}_{L/F}) \;\le\; n - 1 + n\, e(\mathfrak{p}|p)\lfloor \log_p n \rfloor \;\le\; d_\mu - 1 + d_\mu\, e(\mathfrak{p}|p)\lfloor \log_p d_\mu \rfloor.
\]
Using $|\disc(L/\Q)| = |\disc(F/\Q)|^n N_{F/\Q}(\mathfrak{d}_{L/F})$ yields an explicit upper bound $D_{\max}$ on $|\disc(L/\Q)|$.

Making Hermite--Minkowski finiteness~\cite[Ch.~III, Thm.~2.13]{Neu99} explicit, handle $m := [L:\Q] = 1$ directly; for each $2 \le m \le d_\mu [F:\Q]$, Minkowski's Second Theorem~\cite[Thm.~C.2.11]{BG06} (applied to the real lattice $\OO_L \subset \R^m$) supplies $m$ linearly independent algebraic integers $\alpha_1, \dots, \alpha_m \in \OO_L$ with $\prod_{i=1}^m \|\alpha_i\|_2 \le 2^m \omega_m^{-1} D_{\max}^{1/2}$ (where $\|\alpha\|_2^2 = \sum_{\sigma : L \hookrightarrow \C} |\sigma(\alpha)|^2$ and $\omega_m$ is the unit-ball volume in $\R^m$). Since AM--GM on $|N_{L/\Q}(\alpha_i)| \ge 1$ gives $\|\alpha_i\|_2 \ge \sqrt{m}$, every $\|\alpha_i\|_2 \le B_1 := 2^m \omega_m^{-1} m^{-(m-1)/2} D_{\max}^{1/2}$. The nonzero polynomial $\prod_{1 \le a < b \le m} \sum_{i=1}^m c_i(\sigma_a(\alpha_i) - \sigma_b(\alpha_i))$ of degree $\binom{m}{2} < m^2$ cannot vanish on all of $\{0, \dots, m^2\}^m$, yielding a guaranteed-primitive element $\gamma = \sum c_i \alpha_i \in \OO_L$ ($c_i \in \{0, \dots, m^2\}$) with $\|\gamma\|_2 \le m^3 B_1$. This bounds all coefficients of the minimal polynomial of $\gamma$ inside an explicit finite box. Enumerating all irreducible monic $f \in \Z[X]$ in this box, factoring the minimal polynomial of $\theta_F$ over $L = \Q[X]/(f)$ to list all $F$-embeddings $\iota : F \hookrightarrow L$, and keeping pairs $(L, \iota)$ of relative degree $\le d_\mu$ unramified outside $T$ yields all abstract extensions up to $F$-isomorphism. Finally, factoring the relative minimal polynomial of each $L/\iota(F)$ inside $\bar F$ enumerates all $F$-embeddings $\tau : L \hookrightarrow \bar F$; retaining all distinct embedded subfields $\tau(L) \subset \bar F$ produces the desired finite list $L_1, \dots, L_s \subset \bar F$.
\end{proof}

\subsection{Component stabilizers and lexicographic induction proof of Theorem~\texorpdfstring{\ref{thm:fs}}{1.4}}\label{subsec:fs-proof}

\begin{lemma}[Stabilizers of irreducible components of $Y \cap B^\perp$]\label{lem:compstab}
Let $Y \subsetneq A$ be a geometrically irreducible closed subvariety with $B := \Stab^\circ(Y)$ satisfying $1 \le \dim B < \dim Y$, and let $B^\perp \subset A$ be a Poincar\'e complement of $B$. Decompose $Y_\perp := Y \cap B^\perp = \bigcup_{j=1}^t Y_j$ into geometrically irreducible components over an explicit finite extension $F_Y / F$. Then every component $Y_j$ has $\dim Y_j = \dim Y - \dim B \ge 1$ and trivial connected stabilizer $\Stab^\circ(Y_j) = \{0\}$ inside $B^\perp$.
\end{lemma}

\begin{proof}
Under $q : A \to A/B$, $Y = q^{-1}(\overline{Y})$ with $\overline{Y} = q(Y)$ geometrically irreducible of dimension $\dim Y - \dim B \ge 1$. The restriction $q' := q|_{B^\perp} : B^\perp \to A/B$ is a finite \'etale isogeny with kernel $G = B \cap B^\perp$, and $Y_\perp = (q')^{-1}(\overline{Y})$. Since $q'$ is finite and open, every $Y_j$ dominates $\overline{Y}$ and has $\dim Y_j = \dim \overline{Y}$. Moreover, $G$ acts transitively on the fibers of $q'$ and hence on $\{Y_1, \dots, Y_t\}$, so all $Y_j$ share the same connected stabilizer $B'' := \Stab^\circ(Y_j) \subseteq B^\perp$. If $\dim B'' \ge 1$, then $B + B''$ stabilizes $Y = B + Y_\perp$ with $\dim(B + B'') = \dim B + \dim B'' > \dim B$, contradicting $B = \Stab^\circ(Y)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fs}]
We prove by well-founded lexicographic induction on $(n_A, \dim Y) \in \Z_{\ge 1} \times \Z_{\ge 0}$ ($0 \le \dim Y \le n_A$) the statement $\mathcal{P}(n_A, \dim Y)$: for every explicitly presented instance $(A, D, \MMcal, F, S)$ with $\dim A = n_A$ and every geometrically irreducible closed subvariety $Y \subseteq A$ over $F$ with $Y \not\subseteq \Supp(D)$, there is an explicitly computable constant $C(A, D, \MMcal, F, S, Y) > 0$ such that every $P \in Y(F) \cap (A \setminus D)(\OO_{F, S}; \MMcal)$ satisfies $h_D(P) \le C(A, D, \MMcal, F, S, Y)$. Setting $Y = A$ over $F = k$ yields~\eqref{eq:fs-bound}; Figure~\ref{fig:lattice} maps every descent step.

\emph{Case 0 ($\dim Y = 0$).} Since $Y$ is geometrically irreducible over $F$ with $Y \not\subseteq \Supp(D)$, we have $Y = \{P_0\}$ for a single explicit point $P_0 \in (A \setminus D)(F)$; set $C := \max(1, h_D(P_0)) > 0$.

\emph{Case 1 ($\dim Y = n_A$, i.e.\ $Y = A$).} Proposition~\ref{prop:top} outputs an explicit $C_{\mathrm{top}}$ and proper closed $Z_{\mathrm{top}} \subsetneq A$ such that $h_D(P) \le C_{\mathrm{top}}$ outside $Z_{\mathrm{top}}$. Using primary decomposition~\cite{GTZ88, GP08} over an explicit finite extension $F'/F$ (with $S'$ the places above $S$ and base-changed presentation $\MMcal'$), decompose $Z_{\mathrm{top}}$ into geometrically irreducible components $Y_1, \dots, Y_m \subsetneq A$, discard any $Y_i \subseteq \Supp(D)$, invoke $\mathcal{P}(n_A, \dim Y_i)$ ($\dim Y_i < n_A$) on each remaining $Y_i$, and take the maximum with $C_{\mathrm{top}}$.

\emph{Case 2 ($1 \le \dim Y < n_A$).} Compute $\mathrm{law}_A$ (Lemma~\ref{lem:laws}(1)) and $B := \Stab^\circ(Y)$ over $F_0 := F$ (Lemma~\ref{lem:subgroups}(3); set $S_0 := S$, $\MMcal_0 := \MMcal$). Three mutually exclusive branches arise:

\begin{itemize}[leftmargin=1.5em]
\item \emph{Branch (R-a) ($\dim B = \dim Y$, so $Y = x + B$):} Enumerate $\dim Y$-tuples of $\Q$-hyperplanes until $Y \cap L_1 \cap \dots \cap L_{\dim Y}$ is nonempty and $0$-dimensional, and solve over $\bar F_0$ to find an explicit $x \in Y(\bar F_0)$. Put $F_1 := F_0(x)$ with places $S_1$ over $S_0$. On $B \hookrightarrow \PP^{N_B}_{F_1}$ ($\dim B < n_A$, Lemma~\ref{lem:laws}(2)), the translated restriction $D_B := (t_x^* D)|_B$ is effective and ample (since $x + B \not\subseteq \Supp(D)$) with pullback height presentation $h_{D_B}$. Computing transition-unit certificates between $\lambda_{D_B}$ and $\lambda_D \circ t_x$ yields an explicit transfer modulus $N_x$ and finite enlargement $S_2 \supseteq S_1$ such that $|\lambda_{D_B, w}(P - x) - \lambda_{D, w}(P)| \le \log\bw(N_x)$ for all $w \in M_{F_1}$ with equality for $w \notin S_2$. Thus $P - x \in (B \setminus D_B)(\OO_{F_1, S_2}; \MMcal_B)$. Invoking $\mathcal{P}(\dim B, \dim B)$ on $(B, D_B, \MMcal_B, F_1, S_2, B)$ and adding $2\log N_x$ (Lemma~\ref{lem:transfer}) bounds $h_D(P)$.

\item \emph{Branch (R-b) ($\dim B = 0$, i.e.\ $\Stab^\circ(Y) = \{0\}$):} Apply Lemma~\ref{lem:dict} and Theorem~\ref{thm:cosets} to $Y \subseteq A$ over $F_0$ with $\mathrm{law}_A$, complexity $g := g(Y)$, and $e := e(g)$. For any $P \in Y(F_0) \cap (A \setminus D)(\OO_{F_0, S_0}; \MMcal_0)$, either~\eqref{eq:offcut-abs} bounds $h_{\PP^N}(P)$---hence $h_D(P) \le C_{\mathrm{OC}}(Y)$ via~\eqref{eq:ample-cmp}---or there exists an infinite subgroup $H \le A(\bar\Q)$ cut out in degree $\le e$ with $P + H \subseteq Y$. In the second alternative, Lemma~\ref{lem:subgroups}(2)--(3) places $P$ in the explicit closed special set $\Sp_e(Y) := \bigcup_{B' \in \mathcal{B}_e} Y_{B'}$ over $F_e/F_0$. Because $Y$ is geometrically irreducible, $\Stab^\circ(Y) = \{0\}$, and $\dim B' \ge 1$, every $Y_{B'} \subsetneq Y$, so $\Sp_e(Y) \subsetneq Y$ is proper. Decomposing $\Sp_e(Y)$ into geometrically irreducible components $Y'_i$ ($\dim Y'_i < \dim Y$) over $F'/F_e$, discarding $Y'_i \subseteq \Supp(D)$, invoking $\mathcal{P}(n_A, \dim Y'_i)$, and taking the maximum with $C_{\mathrm{OC}}(Y)$ closes Branch (R-b).

\item \emph{Branch (R-c) ($1 \le \dim B < \dim Y < n_A$):} Compute a Poincar\'e complement $B^\perp \subset A$ with $d_\mu = |B \cap B^\perp|$ via Lemma~\ref{lem:subgroups}(4) (enlarging $F_0$ explicitly so $B^\perp$ is defined over $F_0$, with $S_0$ above $S$), and compute the explicit finite list of embedded Chevalley--Weil subextensions $L_1, \dots, L_s \subset \bar F_0$ for $\mu : B \times B^\perp \to A$ via Lemma~\ref{lem:cw}. Decompose $Y_\perp := Y \cap B^\perp = \bigcup_{j=1}^t Y_j$ into geometrically irreducible components over an explicit finite $F_Y / F_0$, and compute all finitely many field factors $M_1, \dots, M_{s'}$ of $\prod_{i=1}^s (L_i \otimes_{F_0} F_Y)$ (realizing every embedded compositum $L_i \cdot F_Y \subset \bar F_0$). By Lemma~\ref{lem:compstab}, every $Y_j$ has $\dim Y_j = \dim Y - \dim B \ge 1$ and $\Stab^\circ(Y_j) = \{0\}$ in $B^\perp$.

For every $P \in Y(F_0) \cap (A \setminus D)(\OO_{F_0, S_0}; \MMcal_0)$, pick $(b, c) \in \mu^{-1}(P)$; Lemma~\ref{lem:cw} gives $(b, c) \in (B \times B^\perp)(L_i)$ for some $i$. Because $Y$ is $B$-invariant, $c = P - b \in Y_\perp(L_i)$, so $c \in Y_j(M_\nu)$ for some $j$ and $\nu$. Apply Theorem~\ref{thm:cosets} to each $Y_j \subseteq B^\perp$ over each $M_\nu$ (with restricted $\mathrm{law}_{B^\perp}$, complexity $g_j = g(Y_j)$, and $e_j = e(g_j)$):
  \begin{enumerate}[label=(c\arabic*)]
  \item \emph{Bounded height for $c$:} $h_{\PP^{N_{B^\perp}}}(c)$ obeys a uniform explicit bound $H_{\max}$ across all $(\nu, j)$. Effective Northcott enumerates all finitely many points $c_1, \dots, c_M \in Y_\perp(\bigcup_\nu M_\nu)$ of height at most $H_{\max}$. For each $c_\ell$ (defined over its corresponding $M_\nu$) with $c_\ell + B \not\subseteq \Supp(D)$, since $P \in c_\ell + B$, invoke Branch~(R-a) over $M_\nu$ with the places above $S_0$ ($\mathcal{P}(\dim B, \dim B)$ with $\dim B < n_A$) to bound $h_D(P)$.
  \item \emph{Coset alternative for $c$:} $c$ lies in the explicit proper closed special set $\Sp_{e_j}(Y_j) \subsetneq Y_j$ (proper since $\Stab^\circ(Y_j) = \{0\}$). Then $P = b + c$ lies in $W_j := \Sp_{e_j}(Y_j) + B \subseteq Y$, which is closed (by properness of addition, with reduced ideal computable by $\mathrm{ACF}_0$ QE, saturation, and radical extraction as in Lemma~\ref{lem:subgroups}(3)) and satisfies $\dim W_j = \dim\Sp_{e_j}(Y_j) + \dim B < \dim Y_j + \dim B = \dim Y$ (since $q' : B^\perp \to A/B$ is finite). Decomposing each $W_j$ into geometrically irreducible components $Y'$ ($\dim Y' < \dim Y$) over $F''/F_Y$, discarding $Y' \subseteq \Supp(D)$, and invoking $\mathcal{P}(n_A, \dim Y')$ bounds $h_D(P)$.
  \end{enumerate}
\end{itemize}

Because every recursive call strictly decreases $(n_A, \dim Y)$ in the well-founded lexicographic order, the algorithm terminates and outputs $C_{\mathrm{eff}}(A, D, \MMcal, k, S)$. Equation~\eqref{eq:ample-cmp} then bounds $h_{\PP^N}(P)$, and effective Northcott enumerates all candidate points in $A(k)$; whenever local membership at the finitely many exceptional places $v \notin S$ is decidable (as for every explicit projective integral model $(\AAcal, \DDcal)$ over $\OO_{k, S}$), testing $P \notin D$ and local membership effectively enumerates $(A \setminus D)(\OO_{k, S}; \MMcal)$ (and in particular $(\AAcal \setminus \DDcal)(\OO_{k, S})$ in mode~(a)).
\end{proof}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[font=\scriptsize, x=1.78cm, y=1.10cm]
  \fill[green!12] (0.58, -0.22) rectangle (4.42, 0.22);

  \draw[-{Latex[length=2mm]}, black!70, line width=0.75pt] (0.55, -0.35) -- (4.58, -0.35) node[anchor=west, black] {$n_A = \dim A$};
  \draw[-{Latex[length=2mm]}, black!70, line width=0.75pt] (0.55, -0.35) -- (0.55, 4.52) node[anchor=south, black] {$\dim Y$};

  \foreach \n in {1,2,3,4} {
    \draw[black!65] (\n, -0.41) -- (\n, -0.29);
    \node[anchor=north] at (\n, -0.43) {$\n$};
  }
  \foreach \d in {0,1,2,3,4} {
    \draw[black!65] (0.49, \d) -- (0.61, \d);
    \node[anchor=east] at (0.46, \d) {$\d$};
  }

  \draw[black!25, dotted, line width=0.65pt] (1,1) -- (4,4);

  \draw[-{Latex[length=2.3mm]}, blue!65!black, line width=1.5pt] (4, 3.84) -- (4, 3.12);
  \node[anchor=west, blue!60!black, align=left] at (4.12, 3.52) {\textbf{Case 1} (solid)\\{\tiny Prop.~\ref{prop:top} (Vojta)}};

  \draw[-{Latex[length=2.3mm]}, violet!75!black, dash pattern=on 5pt off 2pt on 1.3pt off 2pt, line width=1.45pt]
    (3.90, 2.94) .. controls (3.32, 2.58) and (2.68, 2.30) .. (2.12, 2.06);
  \node[text=violet!72!black, fill=white, draw=violet!35, rounded corners=1pt, inner sep=1.8pt, align=center, scale=0.84] at (1.68, 3.00)
    {\textbf{(R-c1)} bounded $c$ (dash-dot)\\[-1pt]{\tiny $(n_A, d) \to (b, b)$}};
  \draw[violet!55!black, line width=0.55pt, -{Latex[length=1.4mm]}] (2.28, 2.83) -- (2.92, 2.49);

  \draw[-{Latex[length=2.3mm]}, brown!70!black, dash pattern=on 2.8pt off 2.0pt, line width=1.45pt] (4, 2.88) -- (4, 2.12);
  \node[anchor=west, brown!65!black, align=left] at (4.12, 2.50) {\textbf{(R-c2)} (short-dash)\\{\tiny $\Sp_{e_j}(Y_j)+B$, $d' < d$}};

  \draw[-{Latex[length=2.3mm]}, orange!80!black, dash pattern=on 6pt off 2.5pt, line width=1.5pt] (2.88, 2.0) -- (2.14, 2.0);
  \node[anchor=north, text=orange!75!black, align=center, scale=0.88] at (2.96, 1.84)
    {\textbf{(R-a)} $Y = x+B$\\[-1pt]{\tiny $(n_A, d) \to (d, d)$ (long-dash)}};

  \draw[-{Latex[length=2.3mm]}, teal!65!black, dash pattern=on 1.6pt off 2.0pt, line width=1.65pt] (4, 1.88) -- (4, 1.12);
  \node[anchor=west, text=teal!60!black, align=left] at (4.12, 1.50) {\textbf{(R-b)} $\Stab^\circ{=}\{0\}$ (dot)\\{\tiny $\Sp_e(Y)$, $d' < d$}};

  \draw[-{Latex[length=1.9mm]}, blue!58!black!80, line width=1.15pt] (2, 1.84) -- (2, 1.12);
  \draw[-{Latex[length=1.9mm]}, blue!58!black!80, line width=1.15pt] (1, 0.84) -- (1, 0.16);

  \foreach \n in {1,2,3,4} {
    \node[fill=green!42!black, draw=green!20!black, line width=0.6pt, minimum size=6.2pt, inner sep=0pt] at (\n, 0) {};
    \foreach \d in {1,...,\n} {
      \ifnum\d=\n
        \node[diamond, fill=white, draw=blue!65!black, line width=1.15pt, inner sep=2.2pt] at (\n, \d) {};
      \else
        \fill[black!78] (\n, \d) circle (2.6pt);
      \fi
    }
  }

  \node[anchor=west, text=green!35!black, align=left] at (4.12, 0.24) {\textbf{Case 0} ($\dim Y = 0$)\\{\tiny terminal base nodes}};

  \node[draw=black!38, fill=white, rounded corners=1.5pt, inner sep=2.5pt, anchor=north west, align=left, font=\tiny] at (0.68, 4.44) {
    \begin{tabular}{@{}cl@{}}
      \tikz[x=1cm,y=1cm,baseline=-2.8pt,sharp corners]\draw[sharp corners, fill=white, draw=blue!65!black, line width=1.05pt] (0,0.11)--(0.11,0)--(0,-0.11)--(-0.11,0)--cycle; & $\dim Y = n_A$ (top) \\
      \tikz[x=1cm,y=1cm,baseline=-2.4pt]\fill[black!78] (0,0) circle (2.3pt); & $0 < \dim Y < n_A$ (interior) \\
      \tikz[x=1cm,y=1cm,baseline=-2.4pt,sharp corners]\draw[sharp corners, fill=green!42!black, draw=green!20!black, line width=0.6pt] (-0.095,-0.095) rectangle (0.095,0.095); & $\dim Y = 0$ (terminal base)
    \end{tabular}
  };
\end{tikzpicture}
\caption{Well-founded lexicographic descent on the integer lattice $(n_A, \dim Y)$ in the proof of Theorem~\ref{thm:fs}. Hollow diamonds mark top-dimensional nodes ($\dim Y = n_A$), small solid circles mark strict interior nodes ($0 < \dim Y < n_A$), and green squares along the shaded base strip mark terminal nodes ($\dim Y = 0$). Each transition class uses a distinct line style and non-red hue and strictly decreases either $n_A$ (Branch~(R-a) long-dashed to $(d, d)$; Subcase~(R-c1) dash-dotted to $(b, b)$ with $b = \dim B < d$) or $\dim Y$ within the same column (Case~1 solid via Proposition~\ref{prop:top}; Branch~(R-b) dotted via $\Sp_e(Y)$; Subcase~(R-c2) short-dashed via $\Sp_{e_j}(Y_j) + B$).}
\label{fig:lattice}
\end{figure}
\FloatBarrier

\section{Discussion}\label{sec:discussion}

\subsection{Consequence for Harris--Tschinkel's Weakly Special Conjecture}\label{subsec:ht}
In dimension $n_A = 1$, every elliptic curve $E$ over a number field $K$ is geometrically simple, and $D = O$ is reduced, snc, and ample. Fix any finite integer weight $m \in \Z_{\ge 2}$, so the marked elliptic curve $(E, (1 - 1/m)O)$ has general type ($\deg(K_E + \Delta) = 1 - 1/m > 0$), and choose a finite set $S$ of finite places of $K$ containing all primes of bad reduction of $E$ so that the Weierstrass model $\mathcal{E}/\OO_{K, S}$ is smooth and proper (hence regular), with closure $\overline{O}$ of $O$. For $t = 1$, Definition~\ref{def:campana} reads $n_w(P, \overline{O}) \in \{0\} \cup [m, \infty)$, matching Javanpeykar's definition of Campana $\OO_{L, T}$-points~\cite[\S1]{Jav26} identically for all $P \in E(L) \setminus \{O\}$.

For every finite extension $L/K$ and every finite set $T$ of finite places of $L$ containing all places over $S$, base-changing $\mathcal{E}$ to $\OO_{L, T}$ yields a smooth proper model of $E_L$ over $\OO_{L, T}$ (and passing to $T_\infty := M_L^\infty \cup T$ and any finite enlargement where the model agrees with the projective closure only relaxes the Campana condition). Applying Theorem~\ref{thm:campana} over $L$ with $r = 1$ gives an explicit height bound---hence finiteness by Northcott---for all Campana $\OO_{L, T}$-points in $(E \setminus \{O\})(L)$, and restoring the single point $P = O$ yields finiteness of all Campana $\OO_{L, T}$-points in $E(L)$, establishing Campana's orbifold Mordell conjecture~\cite[Conj.~4.5, Rem.~4.6]{Cam05}, \cite[Conj.~2.1.9]{Abr09} (with explicit height bounds) for this marked elliptic curve $(E, (1 - 1/m)O)$.

Combined with Javanpeykar's Theorem~A~\cite{Jav26} (building on~\cite{BCJW26}), this implies from the announced inputs~\cite{Alp26} that the Weakly Special Conjecture of Harris and Tschinkel~\cite[Conj.~1.2]{HT00} is false. As Javanpeykar notes~\cite[\S1]{Jav26}, in dimension $1$ the $abc$ conjecture over number fields (also among the statements in~\cite{Alp26}) already implies orbifold Mordell via Smeets~\cite[Thm.~5.3]{Sme17}, and hence also yields the falsity of the Weakly Special Conjecture. Theorem~\ref{thm:campana} supplies an independent effective height-bound proof in dimension $1$ directly from Vojta's inequality and coset elimination while extending effective Campana--Faltings bounds to higher-dimensional geometrically simple abelian varieties ($n_A \ge 2$) and bounded-degree extensions $[F:k] \le r$.

\subsection{All-degree uniformity and bounded-degree Faltings--Siegel}\label{subsec:alldeg}
In Theorem~\ref{thm:campana}, the height bound is uniform across all extensions $F/k$ of bounded degree $[F:k] \le r$. On the open complement $A \setminus Z$, the all-degree branch of Theorem~\ref{thm:vojta}(2) already yields, up to an effective factor depending on the fixed data, a uniform polylogarithmic bound $(\log(2[F:\Q]))^{B_{\mathrm{Voj}}}(1 + \dF(F))$ independent of $r$ (mirroring our companion paper~\cite{Goe26A} on $E_1 \times E_2$). For $n_A = 1$, $Z$ is $0$-dimensional and finite, so its height is bounded uniformly over all extensions $F/k$ and the polylogarithmic all-degree bound follows directly from Theorem~\ref{thm:vojta}(2). In dimension $n_A \ge 2$, however, the coset-elimination bound~\eqref{eq:offcut-abs} on $Z \subsetneq A$ grows as $\ack(17, g' + [F:\Q] + 5)$ in the field degree; moreover, removing the polylogarithmic degree factor altogether (reaching a linear bound in $1 + \dF(F)$) remains open in every dimension.

For ordinary $S$-integral points on a general (non-simple) abelian variety, combining Yamanoi's hyperbolicity theorem~\cite{Yam22} with the hyperbolic logarithmic height inequality of~\cite{Alp26} already yields a bounded-degree bound linear in $1 + \dF(F)$. By contrast, our purely arithmetic proof of Theorem~\ref{thm:fs} currently ties $C_{\mathrm{eff}}$ to a fixed base field $k$, because the intermediate-stabilizer descent (Branch~(R-c), Subcase~(c1)) performs Northcott enumeration of base points $c_\ell \in Y_\perp(M_\nu)$ over Chevalley--Weil extensions. Furthermore, as noted in Remark~\ref{rem:analytic-compare}, both Theorems~\ref{thm:campana} and~\ref{thm:fs} inherit exponential-tower and Ackermann growth from~\cite{Alp26} together with quantifier elimination (and algorithmic desingularization in Theorem~\ref{thm:fs}). These structural bottlenecks motivate two natural open questions:

\begin{question}\label{q:alldeg}
\begin{enumerate}[label=(\arabic*)]
\item On a geometrically simple abelian variety $A$ of dimension $n_A \ge 2$ over $k$, does an effective Campana--Faltings height bound hold uniformly across \emph{all} finite extensions $F/k$ with polylogarithmic degree dependence and no exceptional set (and in every dimension $n_A \ge 1$, linearly in $1 + \dF(F)$)?
\item Can the purely arithmetic-algebraic (Nevanlinna-free) proof of Theorem~\ref{thm:fs} be upgraded to a bounded-degree uniform height bound $h_D(P) \le C(A, D, \MMcal, k, S, r)(1 + \dF(F))$ across all $[F:k] \le r$, and can the tower and Ackermann constants in Theorems~\ref{thm:campana} and~\ref{thm:fs} be replaced by elementary explicit bounds?
\end{enumerate}
\end{question}

\subsection{Non-simple abelian varieties and the totally \texorpdfstring{$\Delta$}{Delta}-degenerate locus}\label{subsec:conj}
Proposition~\ref{prop:sharp} shows that geometric simplicity cannot be dropped for a zero-exceptional-set Campana--Faltings bound: on $E_1 \times E_2$, the smooth ample divisor $D = E_1 \times_{\PP^1} E_2$ restricts along $E_1 \times \{P_2\}$ to $2(Q_1, P_2)$, rendering the weight-$2$ Campana condition vacuous along that translate. At the same time, Step~2 of the proof of Theorem~\ref{thm:campana} (equation~\eqref{eq:campana-outside-Z}) does not use geometric simplicity: it traps all Campana points exceeding the field-dependent bound~\eqref{eq:campana-outside-Z} inside a proper Zariski-closed locus $Z \subsetneq A$, and on any proper subvariety with trivial stabilizer, Theorem~\ref{thm:cosets} bounds all rational points outside positive-dimensional translates.

To isolate the geometric obstruction, let $A \hookrightarrow \PP^N_k$ be an arbitrary abelian variety over $k$ with a reduced effective geometric-snc ample divisor $D = \sum_{i=1}^t D_i$ and $\Delta = \sum_{i=1}^t (1 - 1/m_i) D_i$ ($m_i \in \Z_{\ge 2} \cup \{\infty\}$). Define the \emph{totally $\Delta$-degenerate locus} $Z_{\mathrm{deg}}(A, \Delta) \subseteq A$ to be the Zariski closure of the union of all proper positive-dimensional abelian subvariety translates $T = x + B \subsetneq A_{\bar k}$ over $\bar k$ ($T \not\subseteq \Supp(D_{\bar k})$) such that for every $i \in \{1, \dots, t\}$ and every geometric irreducible component $W$ of $D_i|_T$ over $\bar k$, the schematic multiplicity satisfies $\ord_W(D_i|_T) \ge m_i$ (vacuously satisfied if $D_i|_T = 0$, and impossible whenever $D_i|_T \neq 0$ and $m_i = \infty$).

By Galois invariance, $Z_{\mathrm{deg}}(A, \Delta)$ descends to a closed subset of $A$ over $k$, empty whenever $A$ is geometrically simple or whenever all $m_i = \infty$. Moreover, applying the all-degree branch of Theorem~\ref{thm:vojta}(2) gives an $(F, S)$-independent proper closed subset $Z_0 \subsetneq A$ that must contain every such translate $T$ (since spreading out $D_i|_T$ over $\OO_{F, S_T}$ for a field $F$ with $T(F)$ Zariski-dense makes all of $(T \setminus D)(F)$ strong Campana points, which cannot have bounded height on a dense open subset of $T$ by Northcott); hence $Z_{\mathrm{deg}}(A, \Delta) \subseteq Z_0 \subsetneq A$ is always a \emph{proper} closed subset.

On an abelian surface ($n_A = 2$), $\dim Z_0 \le 1$, so exact computation of $Z_{\mathrm{deg}}(A, \Delta)$ and a bounded-degree height bound for strong (componentwise) Campana points off $D \cup Z_{\mathrm{deg}}(A, \Delta)$ are sketched directly from $Z_0$: decompose $Z_0$, apply Theorem~\ref{thm:cosets} to non-translate curve components, and apply Theorem~\ref{thm:campana} to each non-degenerate elliptic component (using the induced orbifold weight $\lceil m_i / a \rceil \ge 2$ at a contact point of multiplicity $1 \le a < m_i$ for finite $m_i$, and $\infty$ when $m_i = \infty$). In dimension $n_A \ge 3$, however, both exact effective computability of $Z_{\mathrm{deg}}(A, \Delta)$ (since Lemma~\ref{lem:subgroups} lists subvarieties only up to an externally supplied degree bound) and family-uniform bounded-degree Campana bounds along singular restrictions $D|_T$ remain open. These two higher-dimensional obstructions motivate the following conjecture for non-simple abelian varieties:

\begin{conjecture}[Effective Campana--Faltings bounds off the totally $\Delta$-degenerate locus]\label{conj:zdeg}
Let $A \hookrightarrow \PP^N_k$, $D = \sum_{i=1}^t D_i$, $\Delta = \sum_{i=1}^t (1 - 1/m_i) D_i$, and $Z_{\mathrm{deg}}(A, \Delta) \subsetneq A$ be as above (with $n_A \ge 3$ as the open frontier). Then:
\begin{enumerate}[label=(\arabic*)]
\item $Z_{\mathrm{deg}}(A, \Delta) \subsetneq A$ is effectively computable from $(A, \Delta, k)$; and
\item for every finite set of places $S \supseteq M_k^\infty$, every explicit proper integral model $(\AAcal, \{\DDcal_i\})$ of $(A, \{D_i\})$ over $\OO_{k, S}$, and every integer $r \ge 1$, there exists an explicitly computable constant $C = C(A, \Delta, (\AAcal, \{\DDcal_i\}), k, S, r) > 0$ such that every strong (componentwise) $(\AAcal, \Delta)$-$S$-Campana point $P \in (A \setminus (D \cup Z_{\mathrm{deg}}(A, \Delta)))(F)$ with $[F:k] \le r$ satisfies
\[
h_{\PP^N}(P) \;\le\; C\bigl(1 + \dF(F)\bigr).
\]
\end{enumerate}
\end{conjecture}

Note that Conjecture~\ref{conj:zdeg} is restricted to strong (componentwise) Campana points so multi-component overlap at a shared locus does not introduce mixed-weight degeneracies; allows $Z_{\mathrm{deg}}(A, \Delta)$ to be a general proper closed locus rather than a finite union of translates (since in dimension $\ge 3$ a family of degenerate translates can sweep out a non-translate closed subvariety); and overlaps cleanly with our main results: for geometrically simple $A$ ($Z_{\mathrm{deg}} = \emptyset$) it gives the strong-point case of Theorem~\ref{thm:campana}; when all $m_i = \infty$ ($Z_{\mathrm{deg}} = \emptyset$) and $F = k$ it agrees with the snc case of Theorem~\ref{thm:fs}; and Proposition~\ref{prop:sharp} exhibits an explicit translate $E_1 \times \{P_2\} \subseteq Z_{\mathrm{deg}}(E_1 \times E_2, \frac12 D)$.

\clearpage
\appendix
\section{Correspondence with the formal statements}\label{app:formal}

The formal statements used in Theorems~\ref{thm:vojta} and~\ref{thm:cosets}, and discussed in Remark~\ref{rem:analytic-compare}, come from the Lean~4 files in~\cite{Alp26}. The table below gives the exact correspondence.

\begin{center}
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.52\textwidth}p{0.42\textwidth}@{}}
\toprule
File and declaration in~\cite{Alp26} & This paper \\
\midrule
\texttt{VojtaConjecture.lean}: \texttt{Place.\{norm, logNorm, bound\}} (L69--88) & $M_F$, $\nw{\cdot}$, $\log N(w)$, $\bw(N)$ \\
\texttt{Data K D A g} (L294--308), \texttt{Data.exceptional e} (L312--314) & presentation $\Upsilon$ of size $g$, $Z_\Upsilon(e)$ (Def.~\ref{def:presentation}) \\
\texttt{HasModulus} (L274--278), \texttt{Data.IsModulus} (L316--320) & common modulus $N_{\mathrm{mod}}$ at level $G(g)!$ (clause $1 < \varepsilon$ void for $\varepsilon \le 1$) \\
\texttt{LocalHeight.\{height, truncatedCount\}} / \texttt{finrank $\Q$ k} (L182--186, L322--325) & $h_l(P)$, $N^{(1)}_{S, l}(P)$ \\
\texttt{vojtaExplicit} $=$ \texttt{VojtaExplicitWith fiveExponentials threeFold} (L334--345, L376) & Theorem~\ref{thm:vojta}(1)--(2) \\
\midrule
\texttt{EffectiveFaltingsCosets.lean}: \texttt{AbelianVariety.Charts} (L38--51), \texttt{Charts.Coordinates} (L53--56) & standard hyperplane-complement charts $U_j$ and coordinates (Lemma~\ref{lem:dict}) \\
\texttt{IsLawOn} (L293--297), \texttt{AdditionLawsExist} (L311--316) & complete subtraction law $\mathrm{law}_A$ (Lemma~\ref{lem:laws}) \\
\texttt{IsCutOut} (L392--395), \texttt{OffCutCosetsWith} (L397--408), \texttt{CutOutInWeight} (L424--426) & Theorem~\ref{thm:cosets} (divided by $[F:\Q]$ via Lemma~\ref{lem:dict}; cf.\ \texttt{EffectiveMordell.lean} L15 \texttt{absoluteLogHeight}) \\
\texttt{LogForms} (L117--179), \texttt{CosetListWith} (L248--260) & semiabelian logarithmic $1$-form cosets (Remark~\ref{rem:analytic-compare}) \\
\midrule
\texttt{BombieriLangHeights.lean}: \texttt{Brody.boundary} (L291--294), \texttt{LogarithmicHeights.HyperbolicWith} (L365--370), \texttt{Hyperbolic} (L376) & hyperbolic logarithmic height bound with multiplier $\ack(21, g+5)$ (Remark~\ref{rem:analytic-compare}) \\
\bottomrule
\end{tabular}
\end{center}

Three normalization remarks from the correspondence: (i) in \texttt{VojtaConjecture.lean}, \texttt{LocalHeight.height} divides by $[F:k]$ and \texttt{Inequality} divides again by $[k:\Q]$, giving our $1/[F:\Q]$ normalization, and the fourth conjunct of \texttt{Data.IsModulus} is guarded by $1 < \varepsilon$ (vacuous since $\varepsilon \in (0, 1]$ throughout); (ii) \texttt{height} and \texttt{truncatedCount} use finite-support sums, which agree with ours because every local height constructed in Lemma~\ref{lem:present} has finite support; (iii) in \texttt{EffectiveFaltingsCosets.lean}, \texttt{logHeight} and \texttt{coeffHeight} are relative heights ($[F:\Q]$ times absolute height), so dividing \texttt{OffCutCosetsWith} by $[F:\Q]$ yields~\eqref{eq:offcut-abs} directly.

\section{Proof of the Universal Effective Vojta Bridge}\label{app:bridge}

This appendix proves Lemma~\ref{lem:present}. Throughout, $V \subset \PP^n_k$ has saturated homogeneous prime ideal $I \subset S_{\mathrm{hom}} := k[X_0, \dots, X_n]$, and $\theta \in \OO_k \setminus \{0\}$ is a fixed algebraic-integer primitive element of $k$ ($\theta = 1$ if $k = \Q$).

\begin{proof}[Proof of Lemma~\ref{lem:present}]
\emph{(1) Principal affine charts and joint dovetailing.}
For any homogeneous form $F \in S_{\mathrm{hom}} \setminus I$ of positive degree $\deg F \ge 1$, the open set $U_F := V \cap D_+(F)$ is affine with coordinate ring $\OO_V(U_F) = (S_{\mathrm{hom}}/I)_{(F)}$, generated over $k$ by the nonzero ratios $X^\alpha / F$ ($|\alpha| = \deg F$). Letting $t_F$ list all nonzero ratios $X^\alpha / F$ together with $\theta$ (omitting duplicates), we have $k[t_F] = \OO_V(U_F)$ automatically.

Because $\{D_+(F) : \deg F \ge 1\}$ is a basis of the Zariski topology, $V$ is quasi-compact, and every Cartier divisor is locally principal, there exist positive-degree forms $F_0, \dots, F_q \notin I$ and rational functions $\kappa_i, h_i, a_i \in k(V)^\times$ covering $V$ and giving local equations of $K, D, A$ on every $U_{F_i}$ (taking $h_i = 1$ if $D = 0$; when $D = \sum_{a=1}^t D_a$ for Lemma~\ref{lem:enlarge}(2), the joint dovetail simultaneously enumerates local equations $h_{i, a}$ of each component $D_a$ and sets $h_i := \prod_{a=1}^t h_{i, a}$). We dovetail jointly over tuples $((F_0, \dots, F_q); (\kappa_i, h_i, a_i); \varphi; m; (\sigma_0, \dots, \sigma_d))$ by degree and coefficient height in the fixed $\Q$-basis of $k$, testing each candidate tuple in finite time using the standard Gr\"obner-basis, saturation, elimination, and primary-decomposition certificates~\cite{GTZ88, GP08, CLO15} summarized in Table~\ref{tab:certs}.

\begin{table}[!ht]
\centering
\footnotesize
\begin{tabular}{@{}p{0.20\textwidth}p{0.75\textwidth}@{}}
\toprule
Condition & Finite polynomial certificate / decision procedure over $k$ \\
\midrule
Affine cover & Test whether there exist $d_0 \ge \max_j \deg F_j$ and homogeneous $C_{j,a}$ of degree $d_0 - \deg F_j$ with $X_a^{d_0} \equiv \sum_{j=0}^q C_{j,a} F_j \pmod{I}$ for every $0 \le a \le n$ (ideal membership). \\[3pt]
Local equation & On the normal affine ring $\OO_V(U_i)$, compute $\operatorname{div}(f)|_{U_i}$ via primary decomposition of the numerator and denominator ideals of $f$ and verify equality with the given divisor on $U_i$. \\[3pt]
Canonical form & Given $\varphi \in k(V)^\times$ and $\kappa_i$, cover $U_i$ by Jacobian-minor opens $W$ with local $d$-form basis $\eta_W$ of $\Omega^d_{W/k}$; writing $\kappa_i^{-1}\varphi\, d\tau_1 \wedge \dots \wedge d\tau_d = u_W \eta_W$, verify $u_W \in \OO_V(W)^\times$ by ideal membership. \\[3pt]
Global sections & Verify $\sigma_l a_i^m \in \OO_V(U_i)$ on every chart $U_i$ by ideal membership. \\[3pt]
Alg.\ independence & Verify that the elimination ideal of the coordinate relations in the chosen $d$ variables is $(0)$. \\[3pt]
Size polynomial & Eliminate to find an annihilating polynomial of $f$ over $k(\tau)$, take its norm from $k(\tau)$ to $\Q(\tau)$ (eliminating $\theta$), and clear integer denominators to obtain $H_f \in \Z[X, T_1, \dots, T_d]$. \\
\bottomrule
\end{tabular}
\caption{Finite computational-algebra certificates used in the joint dovetail of Lemma~\ref{lem:present}.}
\label{tab:certs}
\end{table}

Pad all coordinate lists $t_{F_i}$ to a common length $s$ by appending $1 \neq 0$; then $\Q(t_0) \supseteq \Q(\theta) = k$ and $\Q(t_0) = k(V)$, and some $d$-element subset $\tau$ of $t_0$ is a separating transcendence basis of $k(V)/k$. When $A$ is effective, $1 \in H^0(V, mA)$ for every $m \ge 1$ and the $k$-subalgebra $R := \bigcup_{m \ge 1} H^0(V, mA) \subset k(V)$ has full transcendence degree $d$ over $k$ (because $A$ is big: given any big-section tuple $(\sigma'_0, \dots, \sigma'_d) \in H^0(V, m'A)^{d+1}$, Steinitz exchange selects $d$ algebraically independent elements $u_1, \dots, u_d \in \{\sigma'_0, \dots, \sigma'_d\} \subset R$); taking $m \ge 1$ with $1, u_1, \dots, u_d \in H^0(V, mA)$ and setting $\sigma_0 := 1$, $\sigma_l := u_l$ ensures that restricting the dovetail to $\sigma_0 = 1$ halts. Setting $g := \max(q + s, m, \max_f \max(\deg H_f, \lceil \log_2 \|H_f\|_{\ell^1} \rceil))$ yields a valid presentation $\Upsilon$ of size $g$.

\emph{(2) Chart rule $M_0$ and finite support.}
Given $P \in V(F)$ and $w \in M_F$, choose homogeneous coordinates $(X_0(P) : \dots : X_n(P)) \in F^{n+1} \setminus \{0\}$ and an index $a$ maximizing $\nw{X_a(P)}$, so $\nw{X_b(P)/X_a(P)} \le 1$ for all $b$. Dividing the cover certificate $X_a^{d_0} \equiv \sum_{j=0}^q C_{j,a} F_j \pmod I$ by $X_a^{d_0}$ gives $\sum_{j=0}^q c_{j,a} f_{j,a} = 1$ in $\OO_V(V \cap D_+(X_a))$, where $f_{j,a} = F_j / X_a^{\deg F_j}$ and $c_{j,a} = C_{j,a}/X_a^{d_0 - \deg F_j}$ is a polynomial in $X_b/X_a$. Let $d_c \in \N_+$ clear all coefficient denominators of all $c_{j,a}$, $L_c \ge 1$ bound their monomial counts, and $H_c := \max(1, \max |\sigma(\text{coeff})|)$. Evaluating at $P$ (using the $d_w$-th root convention at complex places): at $w \in M_F^0$, the ultrametric inequality yields some $j$ with $\nw{f_{j,a}(P)} \ge \bw(d_c)^{-1}$; at $w \in M_F^\infty$, the triangle inequality yields some $j$ with $|f_{j,a}(P)|_w \ge ((q+1) L_c H_c)^{-1}$, hence $\nw{f_{j,a}(P)} \ge ((q+1) L_c H_c)^{-d_w}$. In both cases $P \in U_j$, and every ratio $X^\alpha / F_j = (X^\alpha/X_a^{\deg F_j})/f_{j,a}$ (as well as $\theta$ and $1$) has $w$-norm at most $\bw(M_0)$ for $M_0 := (q+1) d_c L_c \lceil H_c \rceil \lceil \max_\sigma |\sigma(\theta)| \rceil$. Finally, for fixed $P \notin \Supp(D)$, each $h_j(P)$ with $P \in U_j$ lies in $F^\times$, so $\nw{h_j(P)} = 1$ at all but finitely many $w$; since there are finitely many charts, $l_D(F, P, w) = 0$ for all but finitely many $w$.

\emph{(3) Explicit modulus $N_{\mathrm{mod}}(M)$.}
On each overlap $U_i \cap U_j = U_{F_i F_j}$, $\OO_V(U_i \cap U_j)$ is generated over $k$ by $t_i \cup t_j$. Since $h_i$ and $h_j$ are both local equations of $D$ on $U_i \cap U_j$, the unit $u_{ij} := h_i / h_j$ and its inverse are explicit nonzero polynomials $\Phi_{ij}(t_i, t_j)$ and $\Psi_{ij}(t_i, t_j)$ in $k[t_i, t_j]$ (and identically for $\kappa$ and $a$). For each such $\Phi$, define $N_\Phi(M) := d_\Phi L_\Phi \lceil H_\Phi \rceil (M M_0)^{\deg\Phi} \in \N_+$ and set
\[
N_{\mathrm{mod}}(M) := \prod_{\Xi \in \{K, D, A\}} \prod_{i, j = 0}^q N_{\Phi_{ij}}(M)\, N_{\Psi_{ij}}(M) \in \N_+.
\]
Whenever $P \in U_i \setminus \Supp(D)$ satisfies $\nw{t_{i,l}(P)} \le \bw(M)$ for all $l$, putting $j = j(P, w)$ gives $P \in U_i \cap U_j$ with $\nw{t_{j,l}(P)} \le \bw(M_0)$, and $l_D(F, P, w) + \log\nw{h_i(P)} = \log\nw{(h_i/h_j)(P)}$. Applying Section~\ref{subsec:norm}(4) with common multiple $M_* = M M_0$ to $\Phi_{ij}$ and $\Psi_{ij}$ and divisibility monotonicity gives $|l_D(F, P, w) + \log\nw{h_i(P)}| \le \log\bw(N_{\mathrm{mod}}(M))$ (and identically for $K$ and $A$).
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result and claim in this paper and assumes full responsibility for its correctness.

\end{document}